\documentclass[11pt,letterpaper,twoside]{article}
\usepackage[T1]{fontenc}
\DeclareFontFamily{T1}{paperlm}{}
\DeclareFontShape{T1}{paperlm}{m}{n}{<-> ec-lmr10}{}
\DeclareFontShape{T1}{paperlm}{m}{it}{<-> ec-lmri10}{}
\DeclareFontShape{T1}{paperlm}{m}{sl}{<-> ec-lmri10}{}
\DeclareFontShape{T1}{paperlm}{bx}{n}{<-> ec-lmbx10}{}
\DeclareFontShape{T1}{paperlm}{b}{n}{<-> ec-lmbx10}{}

\usepackage[hmargin=1.25in,top=1.12in,bottom=1.10in,headheight=15pt,headsep=18pt]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Infinitely generated fundamental groups and Euclidean volume growth on the universal cover},pdfsubject={The Milnor and Pan-Rong conjectures for nonnegative Ricci curvature},pdfkeywords={Ricci curvature, fundamental group, asymptotic cone, Euclidean volume growth, Milnor conjecture, Pan-Rong conjecture},bookmarksnumbered=true}
\newcommand{\R}{\mathbb R}\newcommand{\Z}{\mathbb Z}
\newcommand{\T}{\mathbb T}\newcommand{\C}{\mathbb C}
\newcommand{\F}{\mathbb F}
\newcommand{\Ric}{\operatorname{Ric}}\newcommand{\vol}{\operatorname{vol}}
\newcommand{\AVR}{\operatorname{AVR}}\newcommand{\Hess}{\operatorname{Hess}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\V}{\mathcal V}
\newcommand{\Div}{\operatorname{div}}
\newcommand{\PRG}{\Z[1/2]}
\newcommand{\cyc}{C_{2^\infty}}
\newcommand{\Sec}[1]{Section~\ref{#1}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{prop}[theorem]{Proposition}
\newtheorem{cor}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\newcommand{\slink}{\mathcal S}
\newcommand{\flink}{\mathcal H}
\newcommand{\Cone}{\mathcal C}
\newcommand{\diam}{\operatorname{diam}}
\makeatletter
\long\def\@makecaption#1#2{%
 \vskip\abovecaptionskip
 \begingroup\small \noindent\textbf{#1.}\enspace #2\par\endgroup
 \vskip\belowcaptionskip}
\makeatother
\makeatletter
\renewcommand\section{\@startsection{section}{1}{\z@}%
  {-3.1ex \@plus -1ex \@minus -.2ex}{1.6ex \@plus .2ex}%
  {\centering\normalfont\large\bfseries}}
\renewcommand\subsection{\@startsection{subsection}{2}{\z@}%
  {-2.7ex \@plus -.8ex \@minus -.2ex}{1.15ex \@plus .2ex}%
  {\normalfont\normalsize\bfseries}}
\renewcommand{\@seccntformat}[1]{\csname the#1\endcsname.\enspace}
\renewcommand{\l@section}{\@dottedtocline{1}{0em}{1.65em}}
\newcommand{\briefcontents}{\par\medskip
  \begingroup\small\centerline{\bfseries Contents}\vspace{4pt}
  \@starttoc{toc}\endgroup\par}
\makeatother
\begin{document}
\thispagestyle{plain}
\begin{center}
{\Large\bfseries Infinitely generated fundamental groups and\\[4pt]
Euclidean volume growth on the universal cover\par}
\vspace{8pt}
{\small Research draft \quad $\cdot$ \quad December 2026}
\end{center}
\begin{abstract}
For every $n\ge6$ we construct a complete open $n$-manifold
of nonnegative Ricci curvature with fundamental group $\Z[1/2]$
and Euclidean volume growth on its universal cover. This gives
a negative answer to the Pan--Rong question. The normalized
asymptotic volume ratio of the cover can be prescribed in an
interval $(0,\theta_0)$ independent of $n$. The main step is a
proper isometric action of the Pr\"ufer $2$-group on a simply
connected five-manifold. We take successive square roots of
cyclic actions by joining two cones and changing a rotation
weight on the first Hirzebruch surface. The loss of link volume
can be made summable. We also compute asymptotic cones of the
cover with different Euclidean splitting dimensions and exhibit
deck transformations that violate uniform scaling nonvanishing.
\end{abstract}
\briefcontents

\section{Introduction}\label{sec:intro}
Milnor \cite{Mil} asked whether every complete Riemannian
manifold with nonnegative Ricci curvature has finitely generated
fundamental group. The counterexamples of Bru\`e, Naber and
Semola \cite{BNS7,BNS} have sub-Euclidean volume growth on
their universal covers. The following question, known as the
Pan--Rong conjecture, arises from \cite{PR} and is stated
explicitly in \cite[Question~1.4]{BNS}.

\begin{quote}\itshape
If an open manifold $M^n$ has $\Ric_M\ge0$ and its Riemannian
universal cover $\widetilde M$ has Euclidean volume growth,
must $\pi_1(M)$ be finitely generated?
\end{quote}

We use \emph{open} for connected, complete, noncompact manifolds
without boundary. For a complete $d$-manifold $Y$ with
$\Ric_Y\ge0$ put
\[
 \Theta_Y(p,r)=\frac{\vol B_r^Y(p)}{\omega_d r^d},\qquad
 \AVR(Y)=\lim_{r\to\infty}\Theta_Y(p,r),\qquad
 \omega_d=\vol B_1^{\R^d}(0).
\]
Bishop--Gromov comparison gives the limit, and ball inclusions
give its independence of $p$. Euclidean volume growth means
$\AVR(Y)>0$. Equivalently, the unit balls at the base point in
all rescalings $R^{-1}Y$, $R\ge1$, have a common positive lower
volume bound. Here $R^{-1}$ divides distances by $R$.

\begin{theorem}\label{main}
There exists $\theta_0>0$ such that for every integer $n\ge6$
and every $0<\theta<\theta_0$ there is a smooth open Riemannian
$n$-manifold $M^n_\theta$ satisfying
\begin{equation}\label{main-eq}
 \Ric_{M^n_\theta}\ge0,\qquad
 \AVR(\widetilde M^n_\theta)=\theta,\qquad
 \pi_1(M^n_\theta)\cong\PRG=\bigcup_{j\ge0}2^{-j}\Z .
\end{equation}
One may take $M^n_\theta=M^6_\theta\times\R^{n-6}$.
\end{theorem}

The additive group $\PRG$ is torsion-free and abelian of rank
one. Every finite subset lies in one of the proper cyclic
subgroups $2^{-j}\Z$. Thus Theorem~\ref{main} answers the
question negatively in every dimension at least six. In view
of Huang's five-dimensional theorem \cite{H}, this dimension
threshold is sharp.

\subsection{Finite generation and volume growth}

\noindent\emph{Group structure.}
Throughout this discussion we assume $\Ric\ge0$.
For closed manifolds the splitting theorem of Cheeger and
Gromoll \cite{CGsplit} gives virtual abelianness. For open manifolds
Milnor's growth estimate \cite{Mil} and Gromov's theorem
\cite{Gro} imply that every finitely generated subgroup of
$\pi_1(M)$ is virtually nilpotent. Kapovitch and Wilking
\cite{KW} obtained a nilpotent subgroup of the entire fundamental
group with index bounded in terms of dimension. Wilking
\cite{Wil} proved that any failure of finite generation is
witnessed by an infinitely generated abelian subgroup.
Passing to the corresponding cover preserves the Riemannian
universal cover. Thus the reduction to abelian groups applies
equally well to the question above. For background, including
Wei's examples of nonabelian nilpotent groups \cite{Wei}, see
Pan's survey \cite{Survey}.

\smallskip
\noindent\emph{Assumptions on the base.}
The surface case follows from Cohn-Vossen's work \cite{CV}
or the soul theorem of Cheeger and Gromoll \cite{CG}.
In dimension three Schoen and Yau \cite{SY} treated positive
Ricci curvature. Liu \cite{Liu} settled the nonnegative case,
and Pan \cite{P3} gave a direct proof of finite generation.
In arbitrary dimension, Li and Anderson \cite{Li,And} showed
that $\AVR(M)>0$ implies $|\pi_1(M)|\le\AVR(M)^{-1}$.
Wu \cite{Wu} obtained finite generation when
$\vol B_r(p)/r^{n-\alpha}$ has a positive finite limit for
sufficiently small $\alpha\ge0$ depending on $n$.
Wan \cite{Wan} proved finiteness if the lower limit of
$\vol B_{2r}(p)/\vol B_r(p)$ at infinity is sufficiently
close to $2^n$.

Sormani \cite{Sor} proved finite generation under small linear
diameter growth, in particular under linear volume growth, and
showed that infinite generation forces some asymptotic cone of
the base to lack a pole at its base point. In the linear volume
growth case Navarro, Pan and Zhu \cite{NPZ} obtained a
finite-index free abelian subgroup and proved finiteness for
$\Ric>0$. Huang and Huang \cite{HHlin} related the rank of this
subgroup to the Euclidean splitting of the universal cover.
For connections between Euclidean factors at infinity, the
first Betti number and growth of deck orbits, see Pan and Ye
\cite{PY}.

Pan's work on the escape rate of shortest geodesic loops
\cite{PE,PC} gives another connection between finite generation
and the asymptotic geometry of the action. An escape rate below
$1/2$ implies finite generation by the halfway lemma of
\cite{Sor}, and under Euclidean volume growth of the cover it
also gives a quantitative bound for the index of an abelian
subgroup \cite[Theorem~A]{PC}.

\smallskip
\noindent\emph{Counterexamples with collapsing rescalings of the cover.}
Bru\`e, Naber and Semola constructed seven-dimensional examples
realizing every subgroup of $\mathbb Q/\Z$ \cite{BNS7}, followed
by a six-dimensional example with $\pi_1=\mathbb Q/\Z$
\cite{BNS}. Their covers have zero asymptotic volume ratio
\cite[discussion preceding Question~1.4]{BNS}. For each $\varepsilon>0$ their six-dimensional example can be
chosen with $\inf_x\vol B_1(x)>0$ and with
$\vol B_{r_j}(p)\ge r_j^{6-\varepsilon}$ along some sequence
$r_j\to\infty$ \cite[Theorem~1.1]{BNS}. Local noncollapse and
noncollapse under rescaling at infinity are distinct conditions.

In a recent preprint Wu and Yan \cite{WY} construct manifolds
with $\Ric>0$ and fundamental group the Pr\"ufer $2$-group in
dimensions four and five. They also realize every subgroup of
$\mathbb Q/\Z$ in dimension five. Their volume estimates
\cite[Section~8]{WY} include examples with collapsing rescalings
of both base and cover. In fact, in these two dimensions infinite
generation forces $\AVR(\widetilde M)=0$ by the results below.

\smallskip
\noindent\emph{Noncollapsing rescalings of the cover.}
When $\AVR(\widetilde M)>0$, every asymptotic cone of
$\widetilde M$ is a metric cone by Cheeger--Colding theory
\cite{CC}. Pan \cite{Pan} proved finite generation if all these
cones have the same maximal Euclidean splitting dimension.
In particular a unique asymptotic cone suffices. Pan's almost
stability theorem \cite{PA} also gives finite generation and
virtual abelianness if $\AVR(\widetilde M)\ge1-\varepsilon(n)$.
Huang \cite{HP} obtained both conclusions when the universal
cover is almost $k$-polar at infinity.
Pan and Rong \cite[Theorem~0.5]{PR} proved finite generation
assuming a uniform scaling nonvanishing condition on the deck
action in addition to positive volume ratio upstairs. At the
other extreme of base volume growth, Ye \cite{Ye} proved that
if $\AVR(\widetilde M)>0$ and
$\liminf_{r\to\infty}\log\vol B_r^M(p)/\log r<2$, then $M$
is flat with an $(n-1)$-dimensional soul.

Under the volume assumption alone, Huang and Huang
\cite[Theorem~A]{HH} proved finite generation in dimension
four. In a recent preprint Huang \cite[Theorems~1.1--1.3]{H}
establishes the five-dimensional case and proves two results
for $n\ge6$. If every asymptotic cone of the \emph{base} splits
off $\R^{n-5}$, then the group is finitely generated and
virtually abelian. A splitting by $\R^{n-6}$ in every such
cone gives virtual abelianness with an index bound depending
only on $n$ and $\AVR(\widetilde M)$. We will see explicitly
where the examples lie between these conclusions.

Two research drafts posted in December 2026 \cite{Draft6,Draft49}
also propose counterexamples with positive volume ratio upstairs.
For the dyadic translation action and the use of a nontrivial
$S^2$-bundle to change weights, see in particular
\cite[Construction~A]{Draft6}. Both drafts are listed as
awaiting independent verification. We give a self-contained
proof below.

\subsection{The transverse action}
The group in Theorem~\ref{main} arises from the exact sequence
\[
 0\longrightarrow\Z\longrightarrow\PRG
       \longrightarrow\cyc\longrightarrow0,
 \qquad \cyc=\PRG/\Z .
\]
We regard all three groups as discrete. The geometric content of
the construction is the following result.

\begin{theorem}\label{transverse}
For every sufficiently small $q_*>0$ there is a complete simply
connected open five-manifold $N$ with $\Ric_N\ge0$ and
$\AVR(N)=q_*^3$ admitting an effective proper isometric action
of $\cyc$. Its point stabilizers are finite and have unbounded
order.
\end{theorem}

The construction takes place entirely on $N^5$.
An element of order $2m$ interchanges two
copies of the region already constructed for the subgroup of
order $m$. Its square restricts to the old generator. This
arrangement separates different copies of a compact set, but
the interchange introduces a half-turn on the outgoing link.
We remove the half-turn by a sequence of changes of marking on
the first Hirzebruch surface. Each change requires two gluings.
The key estimate, Proposition~\ref{join}, permits an arbitrarily
small prescribed decrease in link volume at \emph{each} gluing,
even as the number of gluings per stage tends to infinity.

\begin{proof}[Proof of Theorem~\ref{main} assuming Theorem~\ref{transverse}]
Choose $q_*=\theta^{1/3}$ and let $N$ be as in
Theorem~\ref{transverse}. Set $k=n-5\ge1$,
$X=\R^k\times N$, and let $e_1$ be the first coordinate vector.
The diagonal action is
\begin{equation}\label{diagonal}
        a\cdot(u,x)=(u+ae_1,[a]x),\qquad
        a\in\PRG,\quad [a]=a+\Z .
\end{equation}
Translation makes it free. If a translate of a compact set
meets that set, projection to $N$ restricts $[a]$ to finitely
many possibilities by properness. Projection to the first
coordinate bounds $|a|$. Each possible residue class is a
translate of $\Z$, hence has finite intersection with this
bounded interval. This proves proper discontinuity despite
the density of $\PRG$ in $\R$.

The product $X$ is complete, simply connected and has
nonnegative Ricci curvature. The quotient $M^n_\theta$ is a
complete smooth manifold with universal cover $X$ and deck
group $\PRG$. Compactness would imply finite generation, so
$M^n_\theta$ is open. The action fixes the last $k-1$ Euclidean
coordinates, giving the asserted product decomposition.

For $p\in N$, slicing a product ball and setting $u=rv$ gives
\begin{equation}\label{product-avr}
 \Theta_X((0,p),r)=\frac{\omega_5}{\omega_n}
 \int_{|v|<1}(1-|v|^2)^{5/2}
       \Theta_N\big(p,r\sqrt{1-|v|^2}\big)\,dv .
\end{equation}
The weight, including the prefactor, integrates to one by the
same calculation in $\R^k\times\R^5$. Since $0\le\Theta_N\le1$,
dominated convergence gives $\AVR(X)=q_*^3$. Thus the range of
admissible $\theta$ is independent of $n$.
\end{proof}

\begin{remark}\label{torsion}
Formula \eqref{diagonal} also applies when the transverse action
is free. For instance, starting with the four-dimensional
Pr\"ufer example of \cite{WY} and taking its universal cover
as the transverse space gives a five-dimensional example with
fundamental group $\PRG$. Its cover still has zero asymptotic
volume ratio by the same slicing argument. The essential step
in Theorem~\ref{transverse} is to retain positive volume ratio
while allowing stabilizers of arbitrarily large order.
\end{remark}

\subsection{Asymptotic cones and rescaled actions}
Write $S^d_a$ for the round sphere of radius $a$,
$S^d_{a,+}$ for its closed hemisphere with the intrinsic metric,
and $\Cone(L)$ for the metric cone over $L$. An asymptotic cone
of $(Y,o)$ is a pointed Gromov--Hausdorff limit of
$(\lambda_i^{-1}Y,o)$ with $\lambda_i\to\infty$.
For an isometry $g$ set
\[
        D_{Y,o}(r,g)=\sup_{x\in B_r^Y(o)}d_Y(x,gx).
\]

\newpage
\begin{theorem}\label{infty}
Let $M=M^n_\theta$ and $X=\widetilde M$ be as above.
Set $a_*=q_*^{3/4}$, where $q_*^3=\theta$. The construction can
be carried out with the following properties.
\begin{enumerate}
\item Two asymptotic cones of $X$ are
\[
 \R^{n-5}\times\Cone(S^4_{a_*})
 \quad\text{and}\quad
 \R^{n-4}\times\Cone(S^3_{q_*}).
\]
\item Along the scales giving the first cone of $X$, the base $M$
has asymptotic cone
\[
                \R^{n-6}\times\Cone(S^3_{a_*,+}).
\]
In each of these three cones the indicated Euclidean factor is
maximal.
\item For $m=2^j$, put $g_m=[1/m]$ on $N$. There exist $p\in N$
and scales $r_m<R_m$, with $r_m\to\infty$ and $r_m/R_m\to0$,
such that
\begin{equation}\label{twoscales}
 \frac{D_{N,p}(r_m,g_m)}{r_m}\longrightarrow0,\qquad
 \liminf_{m\to\infty}\frac{D_{N,p}(R_m,g_m)}{R_m}>0 .
\end{equation}
The same holds on $X$ at $(0,p)$ for the deck transformations
$1/m$.
\end{enumerate}
\end{theorem}

The first assertion exhibits the failure of the stability
hypothesis in \cite{Pan}. Every asymptotic cone of $M$ splits
off $\R^{n-6}$ by Theorem~\ref{main}. Indeed, along any sequence
giving such a cone, one may pass to a subsequence on which the
rescaled six-dimensional factor also converges, by pointed
compactness under a Ricci lower bound. The second assertion shows that this is the
largest splitting common to all of them. Thus one cannot weaken
the splitting in \cite[Theorem~1.2]{H} by even one dimension.
The last assertion tests the \emph{same} isometry at both radii
for each $m$. It disproves the uniform scaling nonvanishing
conjecture \cite[Conjecture~0.7]{PR} already in dimension five.
We also compute the volume of balls in $M$ along the first
sequence of scales in Proposition~\ref{vol-base}.

\smallskip
\noindent\emph{Organization.}
\Sec{sec:plan} describes the geometry and states the local
construction, Proposition~\ref{join}. Assuming this proposition,
we prove Theorem~\ref{transverse} in \Sec{sec:action} and
Theorem~\ref{infty} in \Sec{sec:geometry}.
Sections~\ref{sec:cap}--\ref{sec:annuli} construct the four-dimensional
links, their fillings and the annuli that change one link into
another. \Sec{sec:two} proves Proposition~\ref{join} by joining
two cones along a common hypersurface.

\section{Geometry of the construction}\label{sec:plan}

The proof has an algebraic and a metric requirement. The
generator at each level must extend to the square of the next
generator. At the same time the volumes of the successive
conical links must stay bounded below. We begin with the
obstruction to satisfying the first requirement on round links
alone.

\subsection{The extra half-turn}
Write $\Gamma_j=\langle[2^{-j}]\rangle\le\cyc$. We want a nested
sequence of compact regions carrying the actions of $\Gamma_j$
such that the generator at level $j+1$ interchanges two disjoint
copies of the region at level $j$. Its square must act by the
old generator on the first copy. This is the repeated-copy
construction of \cite[Sections~2--3]{BNS7} and
\cite[Section~2]{BNS}, here with index two at every step.
The interchange will imply properness of the limiting action.

Suppose $m=2^j$ and the old generator acts on the link of a
round conical end in $\R\oplus\C^2$ by
\[
       (t,z,w)\longmapsto(t,e^{2\pi i/m}z,w).
\]
Place two copies along the real axis. Reflection in the middle
exchanges the copies. Combining this reflection with a half-angle
rotation and complex conjugation on the second plane gives
\begin{equation}\label{newroot}
       (t,z,w)\longmapsto(-t,e^{\pi i/m}z,\bar w)
\end{equation}
on a new, larger round link. Squaring gives the desired rotation.
There is a cost. The fixed subspace of the new linear map has
dimension one, whereas we need dimension three to repeat the
construction in the same form.

For a cyclic action of order $d$, weights $(a,b)$ mean the
rotations of the two complex coordinates by $2\pi a/d$ and
$2\pi b/d$, with the real axis fixed. Taking $\Re w$ as real
axis and pairing $t$ with $\Im w$, the map \eqref{newroot} has
weights $(1,m)$ modulo $2m$. To continue we need $(1,0)$.
The two maps cannot be conjugate on the round sphere, as their
fixed sets have different dimensions.

\subsection{Changing a weight by changing the link}
Use the first Hirzebruch surface $\F_1$, viewed as the
nontrivial oriented $S^2$-bundle over $S^2$. In northern
coordinates the torus rotates the longitude $\psi$ of the base
and the longitude $\varpi$ of the fiber. The southern longitude
of the fiber is $\varpi+\psi$. A suitable connection metric
admits an isometry interchanging the base poles and reversing
$\psi$. At this link a change of marking therefore sends
$(a,b)$ to $(-a,b+a)$. On returning to a round link, conjugate
the first complex coordinate. The net effect on the weights is
\begin{equation}\label{weights}
            (1,k)\longmapsto(-1,k+1)\longmapsto(1,k+1).
\end{equation}
Applying this operation $m$ times removes the extra half-turn
modulo $2m$. At every step the isometry on the original compact
piece stays fixed. The two coordinate changes act on different
links, and the region between them changes topology.

\subsection{The local construction}
An exact conical collar of link $(L,h)$ is a product interval
of positive radii with metric $du^2+u^2h$. A marking specifies
an identification of its link with the indicated model, including
the action in these coordinates. Put
\[
      V(q)=q^3\vol(S^4),\qquad
      \slink(q)=S^4_{q^{3/4}},\qquad
      \flink(q)=(\F_1,h_{\F}(q)).
\]
Here $h_{\F}(q)$ is the connection metric of \Sec{sec:cap}
with a fixed small fiber coefficient, scaled to volume $V(q)$.
On $\slink(q)$ the torus acts on $\C^2$ in the standard way.
On $\flink(q)$ it acts by the northern coordinates just described.
The isometry that implements the change of marking is
\eqref{flip} below.

A region with two incoming ends and one outgoing end will have a
compact complement of its three open collars. The incoming
collars contain all sufficiently small positive cone radii, with
the tips omitted. The outgoing collar extends to infinity.
Filling an incoming end means removing a small punctured
neighborhood and attaching a compact manifold along matching
exact collars.

\newpage
\begin{prop}[Joining two conical ends]\label{join}
There is a $q_0>0$ such that the following hold for
$0<q'<q<q_0$.
\begin{enumerate}
\item Both $\slink(q)$ and $\flink(q)$ admit simply connected
complete fillings of dimension five with $\Ric\ge0$. Each filling
is exactly conical outside a compact set and carries an isometric
extension of the indicated torus action.
\item For each row of the following table there is a smooth
five-dimensional region with $\Ric\ge0$ and the specified ends.
The diagonal torus acts isometrically, with the indicated
markings on all three collars.
\begin{center}
\normalfont\renewcommand{\arraystretch}{1.15}
\begin{tabular}{clccc}
\hline
 & Operation & Left input & Right input & Output\\
\hline
$\mathrm{I}$ & Double the order & $\slink(q)$ & $\slink(q)$ & $\slink(q')$\\
$\mathrm{II}$ & Pass to the bundle & $\slink(q)$ & $\flink(q)$ & $\flink(q')$\\
$\mathrm{III}$ & Return to the sphere & $\flink(q)$ & $\flink(q)$ & $\slink(q')$\\
\hline
\end{tabular}
\end{center}
After insertion of simply connected fillings the manifold is
simply connected.
\item In row $\mathrm{I}$ the diagonal $O(4)$ on $\C^2$ acts
isometrically. A commuting isometric involution interchanges
the inputs and acts on the output by $t\mapsto-t$.
The two inputs may be taken identical up to this interchange.
\end{enumerate}
In row $\mathrm{I}$ one may also insert arbitrarily long
identical conical collars on the two input branches, after the
round collars and before the branches meet. Their common link is
$h_{DD}(q,s)$ of \eqref{rot} with $s>0$ arbitrarily small.
Once the preceding geometry on each branch has been fixed,
the ratio of outer to inner radius of these collars may be
chosen arbitrarily large.
\end{prop}

\subsection{Why the volume loss can be small}
The model for the rotational part of a link is
\[
                  d\phi^2+q^2\sin^2\phi\,g_{S^3},
                      \qquad 0<\phi<\pi .
\]
Its cone splits off a line. Translation along this line allows
us to change the center of the cone without any metric error.
We replace the poles by small caps, keeping most of the profile
sinusoidal. A cap is either a ball $D$ or a punctured copy $P$
of $\F_1$. A neck with caps $A,B$ will be denoted by $AB$.
The operation underlying all three rows is
\[
                   AB,\ BC\ \longrightarrow\ AC .
\]
The two copies of $B$ meet at the cut. The triples $(A,B,C)$
in the three rows are $(D,D,D)$, $(D,D,P)$ and $(D,P,D)$.

There are two difficulties in making this description metric.
First, changing the caps and restoring a round or bundle link
requires paths of metrics whose Ricci curvature stays above the
cone threshold \emph{after volume normalization}. We construct
these paths by first increasing the frequency of the sine
profile and only then shortening the neck to zero. Second,
the radial Ricci curvature of an exact cone vanishes. Near the
cut we therefore use a normal smoothing with a sign estimate on
the full Ricci tensor. Only far from both centers do we interpolate
the two metrics. A small conformal change there restores the
curvature bound and leaves an exact cone with a slightly smaller
link. This is where we use the approximate translation symmetry.

\section{The inductive construction}\label{sec:action}

Throughout this section we assume Proposition~\ref{join}.
We use two indices. The level $j$ increases when the cyclic
order doubles. The index $i$ increases at \emph{every} application
of a row of the table. Fix
\begin{equation}\label{indices}
 q_i=q_*(1+2^{-i}),\qquad i_1=1,\qquad
 i_{j+1}=i_j+1+2\cdot 2^j ,
\end{equation}
where $0<3q_*/2<q_0$. At operation $i$ the link parameters are
$q_i$ and $q_{i+1}$. In particular every reference link has
volume at least $V(q_*)$. In particular the relative losses
satisfy
\[
   \prod_{i=1}^{I}\frac{V(q_{i+1})}{V(q_i)}
     =\left(\frac{q_{I+1}}{q_1}\right)^3
          \longrightarrow (2/3)^3 .
\]
This product is taken over individual gluings. A fixed positive
fractional loss at every gluing would force
the limiting volume to vanish.

\subsection{Induction hypotheses}
At level $j\ge1$, with $m=2^j$, we construct a compact simply
connected five-manifold $K_j$ with one boundary component, a
metric of nonnegative Ricci curvature and an isometry $A_m$ of
order $m$. We impose the following conditions.
\begin{enumerate}
\renewcommand{\labelenumi}{\textup{(I\arabic{enumi})}}
\item The outer collar is exactly conical with link
$\slink(q_{i_j})$. On this collar $A_m$ preserves the cone
radius and acts by
\[
                 (t,z,w)\longmapsto(t,e^{2\pi i/m}z,w).
\]
\item $K_j\subset\mathrm{int}(K_{j+1})$ with its original metric
tensor. The two copies $K_j$ and $A_{2m}K_j$ are disjoint, and
$A_{2m}^2|_{K_j}=A_m$.
\item The intrinsic distance in $K_{j+1}$ from $K_j$ to
$\partial K_{j+1}$ is at least one. The last round collar at
each level may be extended to any prescribed finite radius
before proceeding.
\end{enumerate}
These conditions concern the Riemannian tensor and the cost
of leaving a region. A later extension may shorten the distance
between points of an earlier region.

For the initial stage truncate the round filling of
Proposition~\ref{join} at $q_1$ and take the torus element that
rotates $z$ by $\pi$. At all subsequent stages we can attach a
new region without changing the old metric. Dilate the new region
until its incoming exact cone contains the required gluing radius.
Extend the old collar if necessary and identify the cone
coordinates. The second input is an identical copy in row
$\mathrm{I}$ and an independently scalable fresh filling in
the other two rows.

\subsection{Taking a square root}
Use row $\mathrm{I}$ with $i=i_j$. Write
$\zeta=e^{2\pi i/(2m)}$. On the joining region take the
interchange followed by $(z,w)\mapsto(\zeta z,\bar w)$.
Call this isometry $S$. The square rotates $z$ by $\zeta^2$
on each input.

Let $\Phi$ be the copy isometry from the left piece to the
right piece, and $i_L$ the marked left collar identification
into the joining region. Define the right identification by
$i_R=S i_L\Phi^{-1}$. On the left and right pieces use the
maps $\Phi$ and $A_m\Phi^{-1}$ respectively. Indeed,
\begin{equation}\label{copy}
         S i_L=i_R\Phi,\qquad S i_R=i_L A_m\Phi^{-1}
\end{equation}
by $S^2 i_L=i_L A_m$. These are both compatibility conditions
on the overlap. In particular complex conjugation need never
be extended to the interior of $K_j$. The resulting isometry
has order $2m$, since it interchanges the copies, squares to
$A_m$ on the left, and has $2m$-th power equal to the identity
on every piece. The action on the new round collar is
\eqref{newroot}, with weights $(1,m)$ in the new coordinates.

\subsection{Restoring the round action}
Suppose the generator on a round collar has weights $(1,k)$
modulo $2m$. Apply row $\mathrm{II}$ with this torus element on
the old collar and the fresh bundle filling. On reaching the
bundle reference metric, use the isometry \eqref{flip} to change
the marking. The weights are now $(-1,k+1)$. In row
$\mathrm{III}$ use these weights on both inputs and conjugate
the first complex coordinate on the outgoing round link.
This gives $(1,k+1)$, as in \eqref{weights}.

More explicitly, at a change of marking by an isometry $J$, we
glue by $J$ and use $JgJ^{-1}$ on the next piece if the incoming
action is $g$. It suffices that a single torus element act on
the old compact piece. The generator retains order $2m$ because
it has that order on the region already built and its $2m$-th
power is trivial on every new piece.

After the doubling and $h$ such pairs of operations the round
link and the weights are
\begin{equation}\label{cycle}
         \slink(q_{i_j+1+2h}),\qquad (1,m+h)\pmod{2m},
                           \qquad 0\le h\le m .
\end{equation}
In particular $h=m$ gives exactly (I1) at level $j+1$.
Condition (I2) follows from \eqref{copy}, since all subsequent
attachments preserve the two copies and the map between them.
The simple connectivity assertion follows at each operation
from Proposition~\ref{join}. Extending the last round collar
gives (I3).

\begin{remark}
For example, in passing from order four to order eight the
second weights on successive round links are $4,5,6,7,0$ modulo
eight. At the middle link the square of the new generator has
second weight $4$ modulo eight. It acts there by a half-turn,
although on the last link it fixes the entire second plane.
This intermediate action will be used in \Sec{sec:geometry}.
\end{remark}

\subsection{The limit and its isometries}
Let $N=\bigcup_{j\ge1}\mathrm{int}(K_j)$, with the metric supplied
by (I2). It is a smooth connected manifold without boundary,
with $\Ric_N\ge0$. Every loop is contained in one $K_j$ and contracts there,
hence also in $\mathrm{int}(K_{j+1})$. Fix $p\in\mathrm{int}(K_1)$ in the compact
part preceding the first long collar. A curve from $p$ leaving
$K_j$ must cross all preceding boundaries in order of first
exit. By (I3) those crossings cost at least $j-1$. Hence every
bounded ball lies in a compact stage, which proves completeness.

For $x\in K_k$, $k\ge j$, define
\begin{equation}\label{action}
         [a/2^j]x=A_{2^k}^{\,a2^{k-j}}x,\qquad a\in\Z .
\end{equation}
The order at level $k$ makes this independent of the
representative of the residue class. The square relation makes
it independent of $k$, and writing several elements at a common
level verifies the group law. Each map is smooth and isometric
on the exhausting interiors. The action is effective by the
orders of the generators.

If an element first belongs to $\Gamma_k$ with $k>j$, it is an
odd power of $A_{2^k}$ there. By (I2), $A_{2^k}^2$ preserves $K_{k-1}$, so every odd
power of $A_{2^k}$ takes $K_{k-1}$ to its disjoint copy. Consequently
\begin{equation}\label{proper}
      \{\gamma\in\cyc:\gamma K_j\cap K_j\ne\varnothing\}
                    =\Gamma_j .
\end{equation}
Every compact set is contained in some $K_j$, so the action is
proper. On the last collar of $K_j$ a point with $z=0$ is fixed
by $\Gamma_j$. By \eqref{proper} its stabilizer is exactly
$\Gamma_j$.

\subsection{The asymptotic volume ratio}
Here we make the length choices for the last collars. At level
$j$ let $C_j$ be the compact part preceding the last round
collar, let $\ell_j$ be its initial cone radius and put
$\delta_j=\diam(C_j)$ in the intrinsic metric. With $m=2^j$ choose
\begin{equation}\label{long}
 r_m>m\big(1+\ell_j+\delta_j+\vol(C_j)^{1/5}\big)
\end{equation}
and extend the collar beyond $(m+3)r_m$. This is a finite
choice at the current stage. Write $V_j=V(q_{i_j})$.

Every path from $p$ leaving $K_j$ must first cross this collar.
In particular $B^N_{r_m}(p)$ stays in $K_j$. A point at radius
$u$ in the collar can be reached by first going through $C_j$
to the foot of its radial segment and then following that
segment. Conversely, after its last entrance through the inner
boundary, any such path must travel at least $u-\ell_j$
in the radial direction. Integration of the two shell bounds gives
\begin{align*}
 \vol B^N_{r_m}(p)
  &\ge \frac{V_j}{5}
          \big((\ell_j+r_m-\delta_j)^5-\ell_j^5\big),\\
 \vol B^N_{r_m}(p)
  &\le \vol(C_j)+\frac{V_j}{5}
          \big((\ell_j+r_m)^5-\ell_j^5\big).
\end{align*}
Divide by $\omega_5 r_m^5$ and use \eqref{long},
$V_j\to V(q_*)$ and $5\omega_5=\vol(S^4)$. The subsequential
limit is $q_*^3$. Bishop--Gromov monotonicity gives
$\AVR(N)=q_*^3$, completing the proof of
Theorem~\ref{transverse} subject to Proposition~\ref{join}.
\hfill$\square$

\section{Geometry at infinity}\label{sec:geometry}

We prove Theorem~\ref{infty} using three exact collars
encountered during a single
pass from order $m$ to order $2m$. The first and third have
round links. The second occurs on the left branch of the doubling,
before that branch meets its copy. Figure~\ref{fig:scales}
locates all three in the induction.

\begin{figure}[ht]
\centering
\setlength{\unitlength}{1pt}
\begin{picture}(406,85)
\small
\put(6,60){\makebox(0,0)[l]{$K_j$}}
\put(6,22){\makebox(0,0)[l]{$K_j'$}}
\put(31,60){\line(1,0){80}}
\put(31,22){\line(1,0){80}}
\put(51,60){\circle*{4}}
\put(91,60){\circle*{4}}
\put(51,22){\circle{4}}
\put(91,22){\circle{4}}
\put(51,73){\makebox(0,0){$r_m$}}
\put(91,73){\makebox(0,0){$\lambda_j$}}
\put(51,9){\makebox(0,0){$S^4$}}
\put(91,9){\makebox(0,0){$DD$}}
\qbezier(111,60)(128,60)(149,41)
\qbezier(111,22)(128,22)(149,41)
\put(126,41){\makebox(0,0){$\mathrm{I}$}}
\put(149,41){\line(1,0){235}}
\put(164,41){\circle{4}}
\put(267,41){\circle*{4}}
\put(370,41){\circle{4}}
\put(164,26){\makebox(0,0){$(1,m)$}}
\put(267,26){\makebox(0,0){$(1,3m/2)$}}
\put(370,26){\makebox(0,0){$(1,0)$}}
\put(267,55){\makebox(0,0){$R_m$}}
\put(215,54){\makebox(0,0){\scriptsize $m/2$ pairs}}
\put(319,54){\makebox(0,0){\scriptsize $m/2$ pairs}}
\put(385,41){\makebox(0,0)[l]{$K_{j+1}$}}
\end{picture}
\caption{A doubling and the ensuing changes of weight. Filled
points mark the three scales based in the upper copy. Each pair
consists of rows II and III. The weights on the three outgoing
round collars are read modulo $2m$.}
\label{fig:scales}
\end{figure}

There are two comparisons. At scales $r_m$ and $\lambda_j$ we
compare the underlying spaces, forgetting the action. At scales
$r_m$ and $R_m$ the links are both round and we compare the
action of $[1/m]$. We choose the scales successively so that
$r_m/\lambda_j$ and $\lambda_j/R_m$ tend to zero. As before,
scaling a space by $\lambda^{-1}$ divides distances by $\lambda$.

\newpage
\subsection{Long collars and asymptotic cones}

\begin{lemma}\label{longcone}
Suppose a complete pointed manifold $(Y,p)$ contains compact
domains $E_i$ containing $p$, each followed by a full exact
conical collar $[a_i,b_i]\times L_i$ attached at its entire
inner boundary $\partial E_i$. Suppose that the union of $E_i$
with this collar has only the outer boundary, and that
\[
 \frac{a_i+\diam(E_i)}{\lambda_i}\to0,\qquad
 \frac{b_i}{\lambda_i}\to\infty,\qquad \lambda_i\to\infty ,
\]
where the diameters are intrinsic. If $L_i$ converge to a compact
length space $L$ in Gromov--Hausdorff distance, then
$(\lambda_i^{-1}Y,p)$ converge to $\Cone(L)$ based at its vertex.
\end{lemma}
\begin{proof}
Fix a radius $A$ in rescaled units. For large $i$ a path from
the base point to the outer boundary has length greater than
$4A+1$, so a minimizing path between points of the $A$-ball
cannot exit that boundary. Compare the rescaled core and collar
with the cone ball of radius $b_i/\lambda_i$ over $L_i$, using
intrinsic distances. Radial truncation on the cone is
$1$-Lipschitz.
Collapsing a compact set in a length space changes distances by
at most its diameter, since a path using the collapsed point
need only visit it once. Collapse the core on one side and the
ball about the vertex of radius $a_i/\lambda_i$ on the other.
The quotient annuli have the same length metric, with their inner
boundaries identified to a point. The resulting distance error
is at most $(\diam(E_i)+2a_i)/\lambda_i$. Points on the boundary
of the comparison balls may be moved radially by this much.
Finally, convergence of the links implies convergence of the
cones on bounded balls by the cone distance formula
\[
 d^2((r,x),(t,y))=r^2+t^2-2rt\cos\big(\min\{\pi,d_L(x,y)\}\big).\qedhere
\]
\end{proof}

Apply Lemma~\ref{longcone} with \eqref{long}. It gives
\[
              (r_m^{-1}N,p)\ \longrightarrow\
                           \Cone(S^4_{q_*^{3/4}}).
\]
For the second collar take the additional $DD$ collar of
Proposition~\ref{join} on the designated left branch. At the
$j$-th doubling take $s=s_j\to0$. Let $E_j$ be the preceding compact
part and $a_j$ the initial radius of this collar, both fixed
before its length is chosen. Choose
\[
          \lambda_j>m(1+r_m+a_j+\diam E_j)
\]
and continue the cone beyond $(m+3)\lambda_j$. Make the identical
choice on the other branch.

The links $h_{DD}(q_{i_j},s_j)$ converge to the spherical
suspension of $S^3_{q_*}$, namely the completion of
\[
        d\phi^2+q_*^2\sin^2\phi\,g_{S^3},\qquad 0<\phi<\pi .
\]
Indeed \eqref{rot} gives smooth convergence on every closed
subinterval of $(0,\pi)$. For fixed small $\alpha>0$, each
omitted end beyond $[\alpha,\pi-\alpha]$ has intrinsic diameter
$O(\alpha)+o(1)$, by radial paths and the shrinking cap diameters.
Collapsing each end to a point gives the assertion by letting
$\alpha$ decrease to zero. The cone on this suspension is
$\R\times\Cone(S^3_{q_*})$, as follows by putting
$(x,y)=(u\cos\phi,u\sin\phi)$ in its cone metric. Taking the
product of both limits with $\R^{n-5}$ proves the first assertion
of Theorem~\ref{infty}. The round links in the two residual
cones have diameter strictly less than $\pi$, so neither cone
contains a line through its vertex. Indeed, equality in the
product triangle inequality forces
each projection of a line to be constant or a constant-speed
line. Hence every line through the
base point lies in the indicated Euclidean factor, which proves
maximality.

\subsection{The quotient along the round scales}\label{sec:basecone}
Let $\bar p$ be the image of $(0,p)$ in $M$, and write
$u=(t,v)\in\R\times\R^{n-6}$. The variation of the group with
scale matters here. The compact set $K_j$ is preserved by
$\Gamma_j$, whereas every other transverse element takes it to
a disjoint copy.

\begin{lemma}\label{base-limit}
At the scales in \eqref{long} one has
\[
    (r_m^{-1}M,\bar p)\ \longrightarrow\
    \R^{n-6}\times\Cone(S^3_{a_*,+}).
\]
\end{lemma}
\begin{proof}
Fix $A>0$ and choose lifts $P_i=(t_i,v_i,x_i)$ of two points in
$B_{Ar_m}^M(\bar p)$ with $P_i\in B_{Ar_m}^X((0,p))$. Such
lifts exist by lifting minimizing geodesics. A translate of
$P_2$ realizing its quotient distance to $P_1$ lies in the
closed ball of radius $3Ar_m$ about $(0,p)$. For large $m$ the
transverse projections of this ball lie in $K_j$, by
\eqref{long} and the length of the collar. By \eqref{proper}
the translation must belong to $m^{-1}\Z$. For each prescribed
residue in $\Gamma_j$ one can choose the integer part so that
the remaining difference in the $t$-coordinates is at most
$1/2$. Hence the unscaled quotient distance differs by at most
$1/2$ from
\[
 \left(|v_1-v_2|^2+
            \min_{\gamma\in\Gamma_j}d_N(x_1,\gamma x_2)^2
       \right)^{1/2}.
\]

Since $p$ and $\gamma p$ both lie in $C_j$, their distance is
at most $\delta_j$. Thus all pairs $(x_1,\gamma x_2)$ lie in
a ball of radius $Ar_m+\delta_j$ about $p$. On this ball the
collapse of the core in Lemma~\ref{longcone} is
$\Gamma_j$-equivariant. It compares the two distances, before
and after passing to the round cone, to within
$(\delta_j+2\ell_j)/r_m$ in rescaled units, uniformly in
$\gamma$. The outer boundary cannot shorten any of these
distances, by the same exit estimate as in that lemma.

On the round cone, $\Gamma_j$ consists of the $m$ equally
spaced rotations of the $z$-plane. On radii at most $A+1$,
replacing this group by the whole circle changes the orbit
distance by at most $\pi(A+1)/m$, using the shortest rotation
to a nearest group element. On the unit sphere with coordinates
$(t,z,w)$ the orbit map is
\[
             (t,z,w)\longmapsto(t,|z|,w)\in S^3_+ .
\]
Indeed the largest inner product of representatives is
$tt'+|z||z'|+\Re(w\overline{w'})$. Taking its arccosine
gives the spherical distance in the closed hemisphere. Scaling
the link by $q_{i_j}^{3/4}$ scales this distance by the same
factor. By the cone distance formula the quotient of the cone
is the cone over this hemisphere.

These estimates give correspondences of vanishing distortion
on bounded balls, sending the core to the vertex. Their images
are asymptotically dense. For a prescribed direction choose a
representative on the round link, use its radial segment in
the collar with first Euclidean coordinate zero, and use $p$
for the vertex. The error in distance from the base point is
$o(1)$ after rescaling, so one may first shorten boundary radii
by $o(1)$. Since $q_{i_j}^{3/4}\to a_*$, this proves the
limit. The hemisphere has diameter $\pi a_*<\pi$, so the
argument for maximality above applies here as well.
\end{proof}

\begin{prop}[Volume growth on the base]\label{vol-base}
The base satisfies $\inf_{y\in M}\vol B_1^M(y)=0$ and
$\vol B_R^M(\bar p)=o(R^{n-1})$. More precisely, along
\eqref{long},
\[
       \lim_{j\to\infty}
       \frac{2^j\,\vol B_{r_m}^M(\bar p)}
            {\omega_{n-1} r_m^{n-1}}=\theta,\qquad m=2^j .
\]
\end{prop}
\begin{proof}
Write $Y=\R^{n-6}\times N$, so $X=\R\times Y$ and
$\AVR(Y)=\theta$ by \eqref{product-avr}, with the case $n=6$
immediate. Choose $z_j\in N$ fixed by $\Gamma_j$ as in
\Sec{sec:action}, and let $y_j\in M$ be the image of $(0,z_j)$.
Every point of $B_R^M(y_j)$ admits a lift to
\[
       [-1/(2m),1/(2m)]\times B_R^Y((0,z_j)).
\]
Indeed, after lifting to the ball of radius $R$, translate by
an element of $m^{-1}\Z$ to place the first coordinate in this
interval. Its action on $Y$ fixes $(0,z_j)$. The covering map
is a local isometry, so volume comparison on $Y$ gives
\[
        \vol B_R^M(y_j)\le m^{-1}\omega_{n-1}R^{n-1}.
\]
Set $R=1$ for the first assertion. For fixed $j$, apply this
estimate at radius $R+d_M(\bar p,y_j)$ and let $R\to\infty$.
Then let $j\to\infty$ to get the little-$o$ bound.

At the point $o=(0,p)\in Y$ the same reduction to a strip
increases the transverse radius by at most $\delta_j$. Conversely,
the open strip of width $1/m$ centered at zero over
$B_{r_m-1}^Y(o)$ projects injectively into $B_{r_m}^M(\bar p)$.
Both transverse projections of any identified pair would be in
$K_j$, forcing their first coordinates to differ by a multiple
of $1/m$ by \eqref{proper}. Only zero is possible. Consequently
\[
 \vol B_{r_m-1}^Y(o)\le m\,\vol B_{r_m}^M(\bar p)
              \le \vol B_{r_m+\delta_j}^Y(o).
\]
Now use $\delta_j/r_m\to0$ and $\AVR(Y)=\theta$.
\end{proof}

\begin{remark}\label{optimal}
The exponent $n-1$ has a group-theoretic explanation. Suppose that
the universal cover of an open $n$-manifold with $\Ric\ge0$
has a deck transformation
$\gamma$ of infinite order with $\langle\gamma\rangle$ of
infinite index. Choose $h$ distinct left cosets with representatives
$\sigma_i$. Put $L=d(\tilde p,\gamma\tilde p)>0$. For all
sufficiently large $R$ the distinct elements $\sigma_i\gamma^l$,
$|l|\le R/L$, move $\tilde p$ by at most $2R$. As in Anderson's
volume argument \cite{And}, translate the part of the Dirichlet
domain about $\tilde p$ lying in $B_R(\tilde p)$ by these
elements. Its volume is $\vol B_R(p)$ and the translates are
disjoint up to null sets. Hence
\[
       h(2\lfloor R/L\rfloor+1)\,\vol B_R(p)
                     \le \omega_n(3R)^n .
\]
Letting $R\to\infty$ and then $h\to\infty$ gives the same
little-$o$ estimate. In our construction we may impose
$r_m\ge e^m$ in \eqref{long}. Proposition~\ref{vol-base} then
gives
\[
     \limsup_{R\to\infty}
       \frac{\log\vol B_R^M(\bar p)}{\log R}=n-1 .
\]
Thus even in these examples one cannot improve the bound to
$O(R^{n-1-\varepsilon})$ for any $\varepsilon>0$.
\end{remark}

\subsection{One isometry at two scales}
Let $g_m=[1/m]$. On the first collar it rotates one plane
through $2\pi/m$. The core $C_j$ is invariant, and on the part
of the collar reached by $B_{r_m}^N(p)$ the radius is at most
$\ell_j+r_m$. Circular arcs in the round link give
\[
 D_{N,p}(r_m,g_m)\le
 \max\{\delta_j,\, 2\pi(\ell_j+r_m)/m\}=o(r_m).
\]
Here the round link radius is at most one.

Use now the third collar, the round one in \eqref{cycle} with
$h=m/2$. Its preceding compact piece has intrinsic diameter
$\delta'$ and its initial cone radius is $\ell'$. At that step
choose $R_m>(m+4)(1+\lambda_j+\ell'+\delta')$ and continue the collar
past $3R_m$. This choice and the preceding two length choices
occur in their order of construction. The generator of order
$2m$ has weights $(1,m+m/2)$, so its square, which represents
$g_m$, has weights $(2,m)$ modulo $2m$.

Take a point $x_m$ at radius $R_m/2$ on the second complex axis.
Then $d(p,x_m)\le\delta'+R_m/2-\ell'<R_m$, and $g_m$ takes
its direction to the antipode. A path from $x_m$ to $g_mx_m$
that leaves the full annulus $[R_m/4,3R_m/4]$ has length at
least $R_m/4$ before its first exit. A path staying inside has
length at least $\pi q_*^{3/4}R_m/4$ by angular projection. Thus
\[
       R_m^{-1}D_{N,p}(R_m,g_m)
          \ge \tfrac14\min\{1,\pi q_*^{3/4}\}.
\]
The passage to the deck action preserves the two estimates.
Write $X=\widetilde M$. By \eqref{diagonal} and the product
distance we have, at every radius $r$,
\[
 D_{X,(0,p)}(r,1/m)^2
             =m^{-2}+D_{N,p}(r,g_m)^2 .
\]
For the upper bound project the product ball to $N$. For the
reverse bound take the whole slice $\{0\}\times B^N_r(p)$. This proves \eqref{twoscales} and completes
the proof of Theorem~\ref{infty}. \hfill$\square$

\smallskip
\noindent\emph{Scaling nonvanishing.}
The uniform statement in
\cite[Definition~0.6 and Conjecture~0.7]{PR} would give, for
fixed $n,v,\delta>0$, a positive lower bound for $D(r,g)/r$
at all $0<r\le s\le1$ whenever $D(s,g)/s\ge\delta$,
$\Ric\ge-(n-1)$ and $\vol B_1(p)\ge v$. On $R_m^{-1}N$
we have $\vol B_1(p)\ge q_*^3\omega_5$ by volume comparison.
Take $s=1$, $r=r_m/R_m$ and any fixed $\delta$ below the last
displayed lower bound. The smaller displacement ratios tend to
zero. This gives the claimed failure of uniformity.

The same calculation on $R_m^{-1}\widetilde M$ identifies the
obstruction to applying \cite[Theorem~0.5]{PR}. The deck group
is abelian and each rescaled unit ball has volume at least
$\theta\omega_n$, yet a single positive function controlling
displacement on all these rescalings cannot exist.

\section{A cap on the first Hirzebruch surface}
\label{sec:cap}

We turn to the proof of Proposition~\ref{join}. The only
nonround cap needed in the construction is
$P=\F_1\setminus\mathring B^4$. It must have a convex round
boundary and, on filling the missing ball, admit a controlled
deformation to a connection metric. A conformal change near a
torus fixed point will give both properties.

We use the sign convention $\Delta=\Div\nabla$ and take the
second fundamental form with normal $\nu$ to be
$\langle\nabla_X\nu,Y\rangle$. A Euclidean ball has positive
outward second fundamental form. Write $g_{S^j}$ for the unit
round metric. Throughout, an inequality $\Ric_h>c$ is shorthand
for $\Ric_h>c h$.

\subsection{Connection metrics}
Use base and fiber polar coordinates $(\theta,\psi)$ and
$(\phi,\varpi)$ and set $x=\cos\theta$, $y=\cos\phi$. In a
north trivialization consider the metric
\[
 g_0=d\theta^2+\sin^2\theta\,d\psi^2+d\phi^2+
        \sin^2\phi\,(d\varpi+\tfrac{1-x}{2}d\psi)^2 .
\]
The south coordinate is $\varpi_S=\varpi+\psi$. This gives
the sphere bundle of a real line plus an oriented two-plane
bundle of Euler number of absolute value one, hence $\F_1$.
The torus rotates $\psi$ and $\varpi$ independently. Its
linear action at $x=y=1$ has the two coordinate characters.
The involution
\begin{equation}\label{flip}
 (x,\psi,y,\varpi)\longmapsto(-x,-\psi,y,\varpi+\psi)
\end{equation}
extends smoothly at the poles by the south gauge. Its pullback
fixes $d\varpi+(1-x)d\psi/2$, so it is an isometry even after
multiplying the fiber metric by any constant $B>0$. Conjugation
by this isometry sends weights $(u,v)$ to $(-u,v+u)$.

We record the curvature computation used twice below.
Let $Q$ be a product of the unit base sphere with a meridian
of dimension one or two, and $h>0$ a function of the meridian.
In the circle metric $Q+h^2(d\varpi+A)^2$ write
$\Omega=dA=\tfrac12\vol_{S^2}$, pulled back from the base.
For horizontal vectors $U,W$ and $V=h^{-1}\partial_\varpi$,
\begin{equation}\label{circleformula}
\begin{split}
 \Ric(U,W)&=\Ric_Q(U,W)-h^{-1}\Hess_Q h(U,W)
 -\tfrac{h^2}{2}\langle\iota_U\Omega,\iota_W\Omega\rangle,\\
 \Ric(V,V)&=-h^{-1}\Delta_Q h+\tfrac{h^2}{2}|\Omega|^2,
       \qquad \Ric(U,V)=0 .
\end{split}
\end{equation}
Here a unit simple two-form has norm one. Indeed, for basic
horizontal lifts the horizontal connection is the lift of the
connection of $Q$ and the vertical component of $\nabla_U W$
is $-h\Omega(U,W)V/2$. The other identities from the Koszul
formula are
\[
 \nabla_U V=\tfrac h2(\iota_U\Omega)^\sharp,\qquad
 \nabla_V U=\nabla_U V+U(\log h)V,\qquad
 \nabla_V V=-\nabla\log h .
\]
Taking the curvature trace gives \eqref{circleformula}. The mixed
terms vanish since $\Omega$ is parallel and
$\iota_{\nabla h}\Omega=0$.

\subsection{A puncture with positive Ricci curvature}
Remove the point $x=y=1$. For the end to open toward the puncture
we want a conformal factor growing slightly faster than the
inverse distance. Since $2-x-y$ vanishes quadratically there, we set
\[
 a=\frac{51}{100},\qquad F=2-x-y,\qquad w_0=-a\log F,\qquad
                       g=e^{2w_0}g_0 .
\]

\begin{lemma}\label{positive}
On the punctured surface we have
$\Ric(g)\ge(341/15000)g_0$ as quadratic forms.
\end{lemma}
\begin{proof}
Let $X=1-x^2$, $Y=1-y^2$, $W=X+Y$,
$\sigma=(1-x)/F$, $\tau=(1-y)/F$, and $d=(\sqrt X,\sqrt Y)^t$.
In the orthonormal frame of base radial, horizontal base angular,
fiber radial and fiber angular directions, the diagonal of
$\Ric(g_0)$ is
\[
              1-Y/8,\quad 1-Y/8,\quad 1,\quad 1+Y/8 .
\]
The off-diagonal entries vanish by \eqref{circleformula}
with $h=\sin\phi$. In particular the horizontal unit angular
field is $e_2=(\partial_\psi-\tfrac{1-x}{2}\partial_\varpi)/\sin\theta$
and $\langle\nabla_{e_2}e_4,e_1\rangle=-\sin\phi/4$.
For a function $w(x,y)$ the possibly nonzero Hessian entries are
\[
\begin{aligned}
 H_{22}&=-xw_x,\quad H_{11}=H_{22}+Xw_{xx},\quad
 H_{44}=-yw_y,\quad H_{33}=H_{44}+Yw_{yy},\\
 H_{13}&=\sqrt{XY}\,w_{xy},\qquad
 H_{24}=-\tfrac14\sqrt{XY}\,w_x .
\end{aligned}
\]
Use $\Ric(e^{2w}g_0)=\Ric(g_0)-2H+2dw^2-
(\Delta w+2|dw|^2)g_0$, with $dw^2=dw\otimes dw$.
Substitute $w=w_0$, so both first partials are $a/F$ and all
three second partials are $a/F^2$. Putting $h(t)=1-5a/3+6a(t-2/3)^2$ and
$J=\mathrm{diag}(h(\sigma)-Y/8,h(\tau))$ gives the two blocks
\begin{equation}\label{ricformula}
\begin{split}
 \Ric_{13,13}&=J+2a(1-a)(WI-dd^t)/F^2,\\
 \Ric_{24,24}&=J+\mathrm{diag}(0,Y/8)+2a(1-a)WI/F^2
                  +\frac{a\sqrt{XY}}{2F}
                         \begin{pmatrix}0&1\\1&0\end{pmatrix}.
\end{split}
\end{equation}
Here the subscripts specify rows and columns in the indicated
orthonormal frame of $g_0$. To check the diagonal terms use
$\sigma+\tau=1$, $W=2F-F^2(\sigma^2+\tau^2)$ and
\[
        \frac{4x+2y}{F}-\frac{3W}{F^2}=1-8\sigma+6\sigma^2
\]
and the identity with $x,y$ interchanged. Since $|d|^2=W$,
the correction in the first block is positive semidefinite.
Moreover $J\ge(1-5a/3-1/8)I=I/40$. In the second block the
off-diagonal norm is at most $aW/(4F)$. The possible deficit
after using the positive scalar term is at most
\[
     \frac{aW}{4F^2}\big[F-8(1-a)\big]_+
           \le \frac{2a(2a-1)}9,
\]
since the bracket vanishes for $F\le3$, and otherwise
$W\le2$ and $F\le4$. Consequently
\begin{equation}\label{localbound}
      \Ric(g)\ge\left(\frac{1}{40}-\frac{2a(2a-1)}9\right)g_0
                       =\frac{341}{15000}\,g_0 .
\end{equation}
All bounds extend by continuity through the coordinate poles
away from the puncture.

\end{proof}

\subsection{A round boundary and a path back to the connection metric}
\begin{lemma}\label{cap}
There is a $\T^2$-invariant metric of positive Ricci curvature on
$P$, with a rotational collar and round unit boundary of outward
principal curvature $\kappa>0$. The torus on the boundary is the
coordinate torus in $\C^2$. Up to scale the metric is conformal to
the restriction of a smooth positive-Ricci metric $\bar g$
on $\F_1$ which is round on a neighborhood of the deleted ball.
There is an invariant positive-Ricci path from $\bar g$ to $g_0$.
\end{lemma}

\begin{proof}
The preceding lower bound is in the reference metric. A change
of the reference metric with bounded curvature error could use
up this bound in the radial direction. We first increase the
radial curvature by a term of order $r^{-1}$.

In exponential coordinates at the puncture, put $r$ equal to
the reference distance. Then $F=r^2/2+O(r^4)$ and
$w_0=-2a\log r+c+O(r^2)$ with bounds on derivatives through
order two. Indeed the Hessian of $F$ at the puncture is $g_0$
and the torus contains the tangent symmetry $-I$, so the
Taylor expansion has no cubic term. The metric is
complete at the puncture since $2a>1$.

Add $-br$ near the point using a cutoff at
a fixed small radius, with $b>0$ small. The change in the radial
Ricci entry is $3b/r+O(b)$ and the mixed changes are $O(b)$.
The tangential entries have positive leading scalar coefficient
$2[1-(2a-1)^2]/r^2$ and change by $O(b/r+b^2)$. These statements
follow from the displayed conformal formula, using
$\Hess r=r^{-1}(g_0-dr^2)+O(r)$. On the fixed cutoff annulus
use openness of strict positivity.

Now replace $g_0$ near zero by the constant curvature one metric
in the same normal coordinates, and replace the exponent there
by $-2a\log r+c-br$. The reference metrics have the same first
jet. With logarithmic cutoffs having bounded first two derivatives
in $\log r$, the total Ricci error in the coordinate frame is
$O(1)$, absorbed by the preceding radial and tangential bounds
when the outer cutoff radius is sufficiently small. More explicitly,
the metric difference has size $O(r^2)$ with derivatives $O(r)$
and $O(1)$, and the same bounds hold for the discarded part of
the exponent. The mixed radial entries before the replacement are
bounded. For clarity, on the region where $-br$ is uncut the
radial entry before this replacement is bounded below by
$341/15000+3b/r-Cb$, by \eqref{localbound}. Thus after fixing
$b$ one can dominate all the bounded errors by reducing the
radius. The logarithmic and radial terms of the exponents are
identical on both sides of the interpolation. Denote the changed reference metric by $\bar g$.

To obtain a path of positive Ricci curvature from $\bar g$
to $g_0$, use a cutoff supported in a sufficiently long
logarithmic interval. More precisely, let $g_1$ be the round
metric in these coordinates and use
$g_0+t\chi(g_1-g_0)$ for $0\le t\le1$, where $\chi$ is one
near the puncture and $r|\chi'|+r^2|\chi''|$ is small. The
Ricci tensor interpolates the two reference Ricci tensors up to
$O(r^2+r|\chi'|+r^2|\chi''|)$, also for all multiples of the
cutoff between zero and one. All replacements are equivariant
since the isotropy acts linearly in exponential coordinates.

In the round region let $d\ell=-e^w dr$ point toward the puncture.
The orbit radius $f=e^w\sin r$ has
$f'=2a-1+br+O(r^2)$ and $f''=-e^{-w}(b+O(r))<0$.
In these formulas the prime denotes $d/d\ell$.
Cut at a small fixed $r$ and scale the orbit radius to one.
This gives the asserted cap. Its boundary identification uses
the tangent representation at the removed point.
\end{proof}

On a fixed collar of the resulting cap, $f''<0$ and
$0<f'<1$ in the outward direction.
Choose the collar inside the region where $\bar g$ is round.
In the link smoothing we use only its outer part, leaving an
untouched subcollar for matching conformal coordinates. Fix this
$P$ once and for all. For $D$ take a round cap smaller
than a hemisphere scaled to boundary radius one. Decrease $\kappa$
if needed to bound both outward slopes from below.

\section{Link metrics and equivariant fillings}\label{sec:links}

We now build the links $AB$ and deform them to the reference
links $\slink(q)$ and $\flink(q)$ of \Sec{sec:plan}. Two
numbers enter this construction. The parameter $q$ sets the
volume and will stay bounded away from zero in the infinite
construction. The parameter $s$ controls the angular size of
the caps and can be taken as small as necessary at each step.

\subsection{The link and its reference metric}
Let $\V(h)$ denote four-dimensional link volume. The common
reference volume is $V(q)=q^3\vol(S^4)$. In $\flink(q)$
fix the fiber coefficient $B_0$ as in Lemma~\ref{fillcap}
below before taking $q$ small. Recall that the Ricci tensor of
$du^2+u^2h$ vanishes in the radial and mixed directions and
equals $\Ric_h-3h$ tangentially. This explains the threshold
in the following lemma.

Fix $q>0$ sufficiently small. For small $s>0$ put
$\nu=1+s^2$, $\ell=(\pi-2s)/\nu$. Take the rotational region
\begin{equation}\label{rot}
 d\phi^2+v(\phi)^2g_{S^3},\qquad
 v(\phi)=q\sin(s+\nu\phi),\qquad 0\le\phi\le\ell ,
\end{equation}
with end caps of types $A,B$ scaled in length by $q\sin s$.
Smooth the two seams as described below. Write $h_{AB}(q,s)$
for the result. The identifications on the boundary spheres use
the same coordinates in $S^3\subset\C^2$ at both ends.

\begin{lemma}\label{path}
There exists $q_0>0$ such that for each $0<q<q_0$ and
all sufficiently small $s>0$, the three links $DD,DP,PD$
admit smoothings identical at copies of a given cap, with
\[
 \Ric(h_{AB})\ge3\nu^2 h_{AB},\qquad
       \V(h_{AB})=V(q)/\nu+O_q(s^4)<V(q).
\]
The profile \eqref{rot} is unchanged for $s^2\le\phi\le\ell-s^2$.
At every common volume $0<V\le V(q)$ the normalized links
admit the following smooth paths at volume $V$ with $\Ric>3$.
\begin{enumerate}
\item The $DD$ link has a path to the round sphere preserving
$O(4)$ and the reflection interchanging poles.
\item The $DP$ and $PD$ links have torus-invariant paths to a
fixed connection metric on $\F_1$ normalized to that volume.
At this reference metric a change of marking takes weights
$(u,v)$ to $(-u,v+u)$.
\end{enumerate}
\end{lemma}

We prove the lemma in three steps. First we control the
smoothing uniformly while the neck closes. We then verify the
curvature inequality at the required volume. Finally we identify
the closed-up metrics and deform them to the reference metrics.

\subsection{A smoothing as the neck closes}
\begin{proof}[Proof of Lemma~\ref{path}]
\emph{Choice of path.}
Allow the parameters of \eqref{rot} to vary, keeping $q$ fixed,
first increasing $\nu$ at fixed $s$, then increasing $s$ to
$\pi/2$. In the first step the terminal frequency is
$\nu_*=Lq^{-1/4}$, with $L$ large and fixed. We use $q$ so
small that $q\nu_*<\kappa/2$. In this proof write $t$ for
the varying value of $s$ and $\mu$ for the varying frequency.

For the metric $d\phi^2+v^2g_{S^3}$ the Ricci eigenvalues
in the meridional and orbit directions are respectively
\[
     -3v''/v,\qquad -v''/v+2(1-v'^2)/v^2.
\]
Thus $v''+\mu^2v\le0$ and $v'^2+\mu^2v^2\le1$ give a lower
bound $3\mu^2$ in both directions. On the neck the first
inequality is an equality and $v'^2+\mu^2v^2=q^2\mu^2$.
On either cap the lower bound is strictly larger for small $q$.
In arclength coordinates each first derivative jump of the
radius function is strictly downward by the slope bound.
In rotational neighborhoods of these jumps $v''+\mu^2v\le0$
holds distributionally and $v'^2+\mu^2 v^2<1$ holds with slack
on the pieces. For the cap collars this uses $f''<0$ and
$|f'|<1$ on fixed collars before scaling, shrinking them if
necessary.

\smallskip
\noindent\emph{One smoothing for all parameters.}
Set $\lambda=q\sin t$. In arclength along the profile convolve
with $\eta_\delta(x)=\delta^{-1}\eta(x/\delta)$, where $\eta$
is smooth, even, of mass one, positive on $(-1,1)$ and zero
outside it. Use
\[
        \delta=\delta_0\lambda\sin^2t,\qquad
        c_\delta=\int\cos(\mu x)\eta_\delta(x)\,dx .
\]
Use the convolved radius divided by $c_\delta$, and cut back to
the original radii well inside the two rotational cap collars.
Use identical cutoffs on all copies of a given cap, fixed in
arclength divided by $\lambda$. Choose $\delta_0>0$ smaller than one tenth of the
lengths of these fixed collars before scaling, and use the same
kernel and the same $\delta_0$ for all three links. The convolution
runs across the entire neck, even when it is shorter than
$2\delta$. All choices are symmetric for $DD$.

This preserves the inequality $v''+\mu^2v\le0$ in the part
using pure convolution. Evenness and the divisor reproduce
the sine profile exactly wherever the kernel sees only that
profile. The vectors $(v',\mu v)$ before convolution lie in
a fixed smaller disk inside the unit disk in the region being
smoothed. Convexity and $1-c_\delta=O((\mu\delta)^2)$ give the
strict disk bound after convolution. In the cutoff subcollars
the change of radius in units of $\lambda$ is
$O((\delta/\lambda)^2)$ in $C^2$ in rescaled arclength, by
Taylor expansion on the fixed smooth caps and $\mu\lambda<\kappa/2$.
The original rescaled inequalities there have strict margins
independent of the parameters for small $q$. These facts prove
$\Ric\ge3\mu^2$ after smoothing.

The volume before smoothing is
\[
  V_{\rm raw}=\frac{q^3\vol(S^3)}{\mu}
        \int_t^{\pi-t}\sin^3 u\,du+C_{AB}\lambda^4,
        \qquad C_{AB}=\vol(A)+\vol(B)>0 .
\]
The change is supported in total length $O(\lambda)$ where
the radius is $O(\lambda)$. The radius changes by $O(\delta)$
by the bounded slopes and the estimate on $c_\delta$. Thus
\begin{equation}\label{volerror}
   |\V-V_{\rm raw}|\le C\delta\lambda^3
                 = C\delta_0 q^4\sin^6t .
\end{equation}
This also covers overlapping smoothing bands. Choose
$\delta_0$ small enough to retain at least
$C_{AB}\lambda^4/2$ of the cap term. At $t=s$, $\mu=\nu$,
the neck is changed only within distance $\delta<s^2$ of a
join and \eqref{volerror} gives the claimed volume expansion.

\subsection{Normalization to a fixed volume}
Normalizing volume $\V$ to $V(q)$ multiplies the lower bound
in metric units by $(\V/V(q))^{1/2}$. It suffices to show
$\mu^4\V>V(q)$. At fixed $t=s$ the neck term alone after
multiplication by $\mu^4$ is increasing in $\mu$ and at
$\mu=\nu$ its ratio to $V(q)$ is $1+3s^2+O(s^4)$.
At $\mu=\nu_*$ and $t\le\pi/4$ this ratio is bounded
below by a positive constant times $L^3 q^{-3/4}$.
For $t\ge\pi/4$ the retained cap term times $\nu_*^4$
is at least $C_{AB}L^4 q^3/8$. Choose $L$ first so that
$\min C_{AB}\,L^4/8>2\vol(S^4)$, then take $q$ small.
These choices suffice on both segments.

\subsection{The limiting metric and the reference paths}
The smoothings depend smoothly on the parameters, including
$t=\pi/2$. Center the interval at zero. In the formula for
the convolution, split the integral at the two moving joins.
The one-sided profiles have smooth extensions in their collar
variables. Integrals of these extensions with moving endpoints
are smooth also when the intervening interval has length zero.
For the local identifications, use arclength from the midpoint
on the neck and the adjacent portions of both cap collars.
A change $\Delta\ell$ in neck length translates the two joins by
$\pm\Delta\ell/2$. Use these translations near the outer edges
of the midpoint chart, with the cap coordinates scaled by the
new value of $\lambda$, and taper to the identity on a smaller
central interval. This is possible even at zero neck length,
since locally the scaled cap collars have width bounded away
from zero. The identifications commute with the torus, and with
the reflection for $DD$. The resulting
family over an interval can be trivialized equivariantly, for
instance by integrating an invariant lift of the parameter vector
field.

At zero neck length the unsmoothed profile in units of $q$
is fixed, the smoothing width in these units is $\delta_0$ and
the divisor is $\int\cos(Lq^{3/4}z)\eta_{\delta_0}(z)\,dz$.
In particular the metrics divided by $q^2$ converge in $C^\infty$
as $q\downarrow0$. This limit has positive Ricci curvature.
On the join the two strictly concave cap profiles meet with
a downward jump, so the convolution at the limiting divisor
one has negative second derivative and slopes of absolute
value less than one. The cutoff subcollars retain both strict
inequalities. The unchanged cap interiors are positive Ricci.

\smallskip
\noindent\emph{Identification of the endpoints.}
At zero length the smoothed $DD$ metric is rotational.
It is equivariantly conformal to a round
sphere. Indeed on a rotational interval the integral of
$d\ell/f(\ell)$, with $\ell$ arclength and $f$ orbit radius,
gives the conformal cylinder
coordinate. Center it at the reflection hypersurface. This
identification extends smoothly at the round poles.
For $DP$ the attached disk and the join are rotational.
The same integral, matched on the unchanged round-reference
collar of $P$, identifies this metric up to scale with a smooth
conformal change of the closed reference metric of
Lemma~\ref{cap}. The parametrization extends at the center
because both radial metrics there are round up to scale.
In unit reference polar distance $r$ and disk-center distance
$d$ the relation near the center is
$\tan(r/2)=C\tan(d/(2R_D))$, with $R_D$ the round radius of
the disk there. This has smooth odd extension with positive
derivative. In the rescaled units $C$ varies continuously with
the profile down to the limiting profile, by the matching integral.
In particular the identification for $DP$ is torus equivariant
and retains the northern characters at the disk center. This
supplies the marking used in row $\mathrm{II}$.

Linear interpolation of the conformal exponents preserves
positive Ricci curvature. In dimension $n$ the quadratic term on a
fixed vector $v$ is
$(n-2)(du(v)^2-|v|^2|du|^2)$, concave in $du$.
Follow the reference path of Lemma~\ref{cap} to $g_0$.

Shrink the fiber metric of $g_0$ by a constant factor $B$ from
one to a fixed small $B_0>0$. The Ricci entries in orthonormal
coordinates are $1-BY/8$ twice, $B^{-1}$, and
$B^{-1}+BY/8$. These last paths, after removing overall scales,
range in a compact positive-Ricci family. The radial conformal
coordinates above depend smoothly on the profiles away from
the centers, with the explicit round formula on fixed end
neighborhoods in the rescaled units. Scaling to the small volume
$V(q)$ gives $\Ric>3$ throughout. Any further constant
shrinking improves this bound. Use smooth reparametrizations
flat at the concatenation points. Use \eqref{flip} at the
connection metric to change weights. Interchanging $DP$ and
$PD$ reverses the meridian while retaining the $S^3$ coordinates.

\end{proof}

\subsection{Filling the reference links}
The next lemma provides the initial pieces for the construction.
Its boundary inequality leaves room to bend the metric to an
exact cone.

\begin{lemma}\label{fillcap}
For a fixed choice of $B_0>0$ and all sufficiently small $q>0$,
both $\slink(q)$ and $\flink(q)$ bound compact simply connected
invariant five-manifolds of positive Ricci curvature with
outward principal curvatures greater than two.
\end{lemma}
\begin{proof}
For the bundle filling take the associated $D^3$-bundle with
the same connection. The transition $\varpi_S=\varpi+\psi$
acts by rotation of the two-plane fixing the third coordinate
and the radius. Thus the torus action extends over the entire
bundle. Use round fiber balls with metric
$dr^2+\rho^2\sin^2(r/\rho)g_{S^2}$ for $0\le r\le r_b=\pi\rho/4$.
Take $B_0=\rho^2/2$. With horizontal metric the unit base
metric the Ricci tensor is positive for small fixed $\rho$.
For clarity, treat $\varpi$ as the circle direction over the
base sphere times the two-dimensional round meridian disk.
Its radius is $h=\rho\sin(r/\rho)\sin\phi$. The horizontal
correction to the base Ricci tensor is $-h^2/8$ in each direction,
the fiber Ricci entries are $2/\rho^2$ with an additional
$h^2/8$ in the circle direction, and the mixed terms vanish.
This follows from \eqref{circleformula},
using $\Hess h=-h g_{\rm meridian}/\rho^2$ in the meridian.
The bounds extend by smoothness over the coordinate degeneracies.
Multiply the horizontal metric by
$(1+\epsilon(r^2-r_b^2))^2$ for a sufficiently small positive
$\epsilon$. This perturbation is smooth at the fiber centers
and preserves positive Ricci curvature on the fixed compact
bundle. The boundary metric is unchanged, with outward
principal curvatures $2\epsilon r_b$ and $1/\rho$ in the
horizontal and fiber directions. The filling retracts to $S^2$.
For the round reference use a round five-ball smaller than a
hemisphere. Scaling these two fixed fillings to the small
prescribed boundary volume proves the final assertion.
\end{proof}

\section{Equivariant annuli with exact conical ends}\label{sec:annuli}

We convert a path of link metrics into a change of link on an
actual manifold. In the varying-link construction of Colding
and Naber \cite{CN}, the path is traversed slowly on a logarithmic
radial scale. Here the small decrease in volume pays for the
radial curvature of the transition. We keep both end collars
exact so that they can be attached at arbitrary radii.

\subsection{Changing the link}

\begin{lemma}\label{transition}
On a closed connected four-manifold with a smooth action of a
compact group, let $h_0,h_1$ be invariant metrics with volumes
$V_0>V_1>0$ and $\Ric>3$. Suppose after scaling both to
volume $V_1$ they are joined by a smooth invariant path at
that volume with $\Ric>3$. There is an invariant annulus
with $\Ric\ge0$, exactly conical at the inner and outer ends
with links $h_0$ and $h_1$ respectively. The exact end
parametrizations may be composed with equivariant diffeomorphisms.
\end{lemma}

\begin{proof}
\emph{Fixing the density.}
Use Moser's argument \cite{Moser} to give the path constant
volume density. For an initial path $G(u)$ solve
$\Delta_{G(u)}v_u=-\tfrac12\tr_{G(u)}\partial_u G$ with
mean zero. The right hand side integrates to zero by the
volume hypothesis. The unique solutions depend smoothly on
$u$ and are invariant, so the flow of $\nabla^{G(u)}v_u$
commutes with the action, including orientation-reversing
elements. Pulling back along this flow gives a path $H(u)$
with $\tr_H\partial_uH=0$ pointwise. The endpoint identification
can absorb the final diffeomorphism.

\smallskip
\noindent\emph{The radial profile.}
Write $c=(V_0/V_1)^{1/4}>1$.
Use $dr^2+f(r)^2 H(u(\log r))$ starting with $f=cr$.
With the link fixed first decrease $f'$ smoothly to $1+\delta<c$
by a concave bend. The initial inequality
$\Ric_{H(0)}>3c^2 H(0)$ permits this. Take $\delta>0$ so small
that $\Ric_H\ge(3(1+\delta)^2+\lambda)H$ on the path for some
$\lambda>0$.

On an interval of logarithmic length $T$ change $u$ from zero
to one by a fixed smooth cutoff in its middle half and set
$d f'/d\log r=-(\delta/T)\xi$, where $\xi$ is a smooth nonnegative
bump in the normalized logarithmic variable of integral one,
bounded below by a positive number on that middle half.
Then $1\le f'\le c$ and $1\le f/r\le c$. We detail the
curvature estimates, since $T$ may depend on the entire
chosen path, even when $V_0-V_1$ is very small.

\smallskip
\noindent\emph{The Ricci tensor.}
For $dr^2+h_r$ let $S=\tfrac12h_r^{-1}\partial_r h_r$ be the
shape operator. The normal-coordinate Ricci equations are
\begin{equation}\label{shape}
\begin{split}
 \Ric_{rr}&= -\tr S'-\tr(S^2),\\
 \Ric_{r\cdot}&=\Div_{h_r}S-d(\tr S),\\
 \Ric_{\tan}^{\sharp}&=\Ric_{h_r}^{\sharp}-S'-(\tr S)S .
\end{split}
\end{equation}
The last line is an endomorphism, with the index raised by $h_r$.
For $h_r=f^2H$ put $E=\tfrac12H^{-1}\dot H$ where a dot is
$d/d\log r$. Then $S=(f'/f)I+E/r$ and $\tr E=0$. Thus
\begin{align*}
 r^2\Ric_{rr}&=-4r^2 f''/f-\tfrac14|\dot H|_H^2,\\
 r^2\Ric_{\tan}^{\sharp}
 &=\frac{r^2}{f^2}\big(\Ric_H^\sharp-(3(f')^2+ff'')I\big)
           -\dot E+(1-4rf'/f)E .
\end{align*}
In the second line $\Ric_H^\sharp$ uses $H$. The mixed
norm times $r^2$ is bounded by
$(r/f)|\Div_HE|_H$. On the moving part
$E,\nabla^HE=O(T^{-1})$, $\dot E=O(T^{-2})$.
The tangential lower bound after multiplication by $r^2$
is at least $\lambda/c^2-O(T^{-1})$. The radial lower bound
is $c_1\delta/T-O(T^{-2})$, since $\xi$ is bounded below there.
The product of the two bounds dominates the squared mixed norm
for $T$ sufficiently large. On the fixed portions use $f''\le0$
and $\Ric_H\ge3(f')^2H$. Finally $f'=1$ on an outer interval
and translating the radial coordinate produces the exact outer
cone.
\end{proof}

\subsection{Attaching an exact cone to a filling}
\begin{cor}\label{filled}
Each reference link of volume $V(q)$ and each incoming link
$h_{AB}(q,s)$ of Lemma~\ref{path} occurs at the end of a complete
simply connected invariant five-manifold with nonnegative Ricci
curvature and an exact exterior cone. For $DD$ one may preserve
$O(4)$ and the meridian reflection.
\end{cor}
\begin{proof}
Start with a reference filling from Lemma~\ref{fillcap}. On the exterior use
$dr^2+f^2 h_{\rm ref}$, starting at $f=1$ with
$1<f'<2$ sufficiently close to one. Take $f''<0$ near the
boundary and decrease the slope smoothly to one, constant
thereafter. For the radial entry and the tangential tensor
the formulas are
\[
   \Ric_{rr}=-4f''/f,\qquad
   \Ric_{\tan}=\Ric_{h_{\rm ref}}-
      \big(ff''+3(f')^2\big)h_{\rm ref}.
\]
The link has $\Ric_{h_{\rm ref}}>3h_{\rm ref}$, so this yields
strict positivity near the join and nonnegativity elsewhere.
The boundary of the exterior has outward shape operator
$-f'(0)I$, taking the join to be $r=0$. On the compact side
the outward shape operator exceeds $2I$ by Lemma~\ref{fillcap}.
The sum is positive definite, the strict case of positive Ricci
gluing due to Perelman \cite{Per}. See also Reiser and Wraith
\cite{RW}.

Here is a direct way to check invariance in this strict case.
Write the continuous joined metric as $dn^2+h(n)$ in signed
normal distance. The tensor $D=h'(0-)-h'(0+)$ is uniformly
positive definite. Convolve $h$ in $n$ with a standard even
smooth kernel $\eta_\delta(n)=\delta^{-1}\eta(n/\delta)$ positive inside its support
$[-\delta,\delta]$. Cut back to the original metric on fixed
outer bands in the strict collar. On the convolution region write $h_{\rm sm}=\eta_\delta*h$.
In the distributional second derivative the jump of $h'$ has
coefficient $-D$. Thus
\[
    h_{\rm sm}''=\eta_\delta*h_{\rm cl}''-D\eta_\delta(n),
\]
where $h_{\rm cl}''$ denotes the two classical second derivatives
off the seam. By \eqref{shape} the contribution of the jump
to the new Ricci tensor in normal and tangential coordinates is
\[
   \frac{\eta_\delta(n)}2
     \begin{pmatrix}
          \tr_{h_{\rm sm}} D&0\\
          0&D
     \end{pmatrix}.
\]
Every other term is bounded, since the first normal derivatives
and the required tangential derivatives are uniformly bounded.

Consider any sequence with $\delta\downarrow0$ and $|n|\le\delta$.
After passing to a subsequence the kernel values either tend to
infinity or stay bounded. In the first case the positive matrix
above dominates. In the second case $n/\delta$ tends
subsequentially to $1$ or $-1$ since $\eta$ is positive on
$(-1,1)$. The mass assigned to the opposite side then tends to
zero. The bounded terms converge to the corresponding one-sided
strictly positive Ricci tensor, while the jump contribution
is nonnegative. Away from the strip use ordinary smooth
convergence on each side. This smoothing commutes with the
isometries of the pieces and leaves the conical end unchanged.
This supplies either reference cone. Since $\V(h_{AB})<V(q)$,
Lemma~\ref{transition} gives a filled incoming cone of any
of the three types by using the path at volume $\V(h_{AB})$.
Attaching collars preserves simple connectivity.
\end{proof}

\section{The two-center gluing}\label{sec:two}

It remains to make the change of topology in Proposition~\ref{join}.
We first state the local result before normalizing the ends.
We use the idea of placing centers along an approximate
splitting line and correcting the exterior by a conformal
change, as in the construction of Hu, Huang and Liu
\cite[Section~3]{HHL}. Here the common cut must accommodate
the punctured Hirzebruch surface $P$. We control the normal
smoothing across this cut before interpolating on the exterior.

\begin{prop}\label{merge}
Take $(A,B,C)$ from $(D,D,D)$, $(D,D,P)$, $(D,P,D)$.
Fix sufficiently small $q>0$. Given $\epsilon>0$ there is
$0<b<\epsilon$ such that for all sufficiently small $s>0$ there
is a smooth five-dimensional region with $\Ric\ge0$, two
disjoint incoming exact cones and an outgoing exact cone. The
respective links are
\begin{equation}\label{three}
       h_{AB}(q,s),\qquad h_{BC}(q,s),\qquad
                     (1-b)^2h_{AC}(q,s).
\end{equation}
The diagonal torus acts isometrically on the whole region,
with the given markings on all three ends. Its actions on the
necks are identified by the identity.
For three round caps the construction has the simultaneous
$O(4)$ action and a commuting involution interchanging the two
centers and reversing the outer meridian. Inserting simply
connected fillings into the two incoming cones gives a simply
connected manifold.
\end{prop}

\begin{proof}[Proof of Proposition~\ref{join} assuming Proposition~\ref{merge}]
Corollary~\ref{filled} supplies the two fillings.
For the three rows of the table use the triples in the order
listed in Proposition~\ref{merge}. Fix $0<q'<q<q_0$, decreasing
$q_0$ once if necessary. First choose the upper bound on $b$
so small that $(1-b)^4 V(q)>V(q')$. With $b>0$ fixed by the
proposition, choose $s$ so small that
\begin{equation}\label{reserve}
 V(q)>\max\{\V(h_{AB}),\V(h_{BC})\},\qquad
                 (1-b)^4\V(h_{AC})>V(q').
\end{equation}
The first inequality holds by Lemma~\ref{path}. The second
follows because the volume of $h_{AC}$ tends to $V(q)$ as
$s\downarrow0$. In particular $s$ may be arbitrarily small.

On each input use Lemma~\ref{transition} to go from the
reference link of volume $V(q)$ to the corresponding link in
\eqref{three}. On the output use the same lemma to reach the
reference link of volume $V(q')$. The paths at the smaller
volumes are given by Lemma~\ref{path}. Indeed the outgoing metric normalized to volume
$V(q')$ is
\[
 \left(\frac{V(q')}{(1-b)^4\V(h_{AC})}\right)^{1/2}(1-b)^2h_{AC}
   =\left(\frac{V(q')}{\V(h_{AC})}\right)^{1/2}h_{AC}.
\]
Thus the entire normalized path of Lemma~\ref{path} can be
multiplied by $(q'/q)^{3/2}$. Extend each input annulus inward
to its omitted cone vertex and the output annulus outward to
infinity. These exact extensions have nonnegative Ricci curvature.
The end identifications from
the volume-density adjustment commute with the prescribed
actions. On the bundle links reversing the order of $D$ and
$P$ leaves the $S^3$ coordinates unchanged.

For three copies of $D$ use identical input annuli transported
by the interchange and the reflection-invariant path on the
output. The $DD$ portions between the input annuli and the
joining region can be extended by any common factor in radius.
Indeed, after attaching the annuli to the two compact inputs,
extend both exact cones as far as desired, then dilate the
joining region so the prescribed radii are inside its incoming
collars. This establishes the last assertion and the order of
choices used in \Sec{sec:geometry}. Adding the annuli leaves the
topological assertion unchanged.
\end{proof}

We turn to Proposition~\ref{merge}, illustrated in
Figure~\ref{fig:two}. The cones are
cut open facing one another. In the cap the cut is a level of
the cone radius. Farther along the cut it is a straight line
in a flat two-dimensional base. We double across the cut and
smooth in the normal direction in a strip of fixed width.
On the straight part the limiting sphere radius is independent
of that normal direction. This fact gives $C^2$ control after
smoothing away from the cap. We can then match a single cone
on a large annulus and correct the interpolation error there.

\begin{figure}[ht]
\centering
\setlength{\unitlength}{1pt}
\begin{picture}(372,126)
\thinlines
\put(10,22){\line(1,0){352}}
\put(186,22){\line(0,1){90}}
\multiput(181,24)(0,5){17}{\line(0,1){2}}
\multiput(191,24)(0,5){17}{\line(0,1){2}}
\qbezier(10,22)(23,111)(186,111)
\qbezier(186,111)(349,111)(362,22)
\qbezier(35,22)(46,94)(186,94)
\qbezier(186,94)(326,94)(337,22)
\qbezier(71,22)(71,58)(107,58)
\qbezier(107,58)(143,58)(143,22)
\qbezier(229,22)(229,58)(265,58)
\qbezier(265,58)(301,58)(301,22)
\put(107,22){\circle*{3}}\put(265,22){\circle*{3}}
\put(107,33){\makebox(0,0){$AB$}}\put(265,33){\makebox(0,0){$BC$}}
\put(186,120){\makebox(0,0){$AC$}}
\put(50,12){\makebox(0,0){$A$}}\put(186,12){\makebox(0,0){$B$}}
\put(322,12){\makebox(0,0){$C$}}
\put(107,10){\makebox(0,0){$\scriptstyle -1$}}
\put(265,10){\makebox(0,0){$\scriptstyle +1$}}
\put(198,71){\makebox(0,0)[l]{\small common cut}}
\put(153,73){\vector(1,0){24}}
\put(150,73){\makebox(0,0)[r]{\small normal strip}}
\end{picture}
\caption{The two-center region in meridian coordinates,
schematically. The small arcs are incoming links. The outer
arcs bound the interpolation annulus. The labels along the
bottom give the caps that close the $S^3$ sections.}
\label{fig:two}
\end{figure}

\begin{proof}[Proof of Proposition~\ref{merge}]
Fix $q$. Constants may depend on $q$ and on the two fixed caps.
There are three successive choices. We bound the interpolation
error by comparison with a fixed model, choose the outer radius
$R$ large enough for the conformal correction to be small, and
only then take $s$ small depending on $R$. The notation $O_R(s)$ permits a constant depending on
$R$. We will use a compact annulus rescaled by $R^{-1}$ to
estimate the error that remains as $s\to0$.

\subsection{The cutting hypersurface}

Take two metric cones with the prescribed incoming links. In each
measure the link angle $\phi$ starting at the facing cap $B$,
so that on the sine portion of the link
\[
 g=du^2+u^2 d\phi^2+F^2g_{S^3},\qquad
 F=uq\sin(s+\nu\phi),\qquad (t,y)=(u\cos\phi,u\sin\phi).
\]
Here $u$ is the cone radius, and $t$ increases toward the
other center on the facing ray. The angular coordinate is
understood only on the neck, with the end caps attached.
In the part near the facing ray the base is exactly $dt^2+dy^2$.
On $0\le y\le7R$ choose a smooth concave function $p$ equal to
$\sqrt{1-y^2}$ on $0\le y\le2s$. On $[2s,4s]$ multiply the
second derivative of this circle graph by a smooth nonincreasing
cutoff equal to one near $2s$ and zero near $4s$, integrating
with the same initial data. Continue affinely. Thus for $y\ge4s$
\[
             p(y)=1+O(s^2)-m y,\qquad 2s\le m\le5s .
\]
Use this affine continuation to height $7R$. Between $7R$
and $8R$ replace $p$ by $1+\rho(y/R)(p-1)$ with a smooth
cutoff $\rho$ equal to one up to $7$ and zero from $8$ on.
This last extension specifies only the underlying manifold and
need not be concave. We use the curvature estimates for the
double only below height $6R$. The metric will already be an
exterior cone before we reach the extension.
For small $s$, $p\ge 9/10$ on $[2s,\infty)$ and
$p-yp'>0$ everywhere, since on the cutoff interval
$|p-1|+y|p'|=O_R(s)$.

Across the entire facing cap use the cut $u=1$. Continue
along the adjacent neck on $u=1$ up to $y=2s$, then on the
graph $t=p(y)$, keeping the side containing the center.
The graph lies in the angle range $0\le\phi<\pi/2$.
Its noncircular part begins in the exact sine region, by
Lemma~\ref{path}. The two cuts agree isometrically in inward
collars. The only cap reached is the common $B$, with identical
local smoothing on both copies. Outside this smoothing region
the sine profiles agree by reflection. Identify the cuts by the
identity in cap coordinates and in $S^3$ coordinates.

The cut on each side is $B$ with an infinite $S^3$ collar.
Every ray of the original cone meets it at most once.
Indeed $y/p(y)$ is strictly increasing, and ranges from
zero to infinity. Rays through the facing cap end at $u=1$
and rays pointing away from the graph are unrestricted.
Each retained side therefore retracts radially to a small
incoming link. With fillings attached, each side retracts
onto its filling. The common cut is connected, so van Kampen
applied with open collars proves the topological assertion
of the proposition. The outgoing end constructed below is
a product topologically and can be truncated.

We work out the geometry up to height $6R$, with room to
spare before the auxiliary extension. Let $n\ge0$ be the inward normal coordinate on either side and put
$g=dn^2+h_n$, $L=h'_n/2$. The inward parallels exist on a
fixed strip $0\le n\le 2\eta$ for a small constant $\eta>0$
independent of $s$. On the radial portion this is just
$u=1-n$. On the graph the base normal map is
\[
 (t_n,y_n)=
 \left(p(y)-\frac{n}{\sqrt{1+p'^2}},
       y+\frac{np'}{\sqrt{1+p'^2}}\right).
\]
Writing $k=-p''/(1+p'^2)^{3/2}$, we have $0\le k\le2$
and $\partial_y y_n=1-nk>0$. The absolute Jacobian
is $(1-nk)\sqrt{1+p'^2}$. In particular for $y\ge2s$
we have $y_n\ge 2s(1-n)$ and the normal segment stays on the
sine portion. Indeed $t_n\le 1+O(s^2)$ and $t_n>0$, so
$\phi_n\ge\arctan(2s(1-n)/(1+O(s^2)))>s^2$ while
$\phi_n<\pi/2$. At fixed $y_n$ the derivative of $t_n$ with
respect to $n$ is $-\sqrt{1+p'^2}$. This gives injectivity by
the ordering of the parallel graphs, which join the radial
collars smoothly.
Use, for example, $2\eta<10^{-3}$.

Here are the estimates needed for doubling the collar. On the
radial part $L=-h_n/(1-n)$ and $\Ric(h_n)>0$. On the remaining
part let $T$ be the unit meridian tangent to a parallel, $N$ the
inward unit normal, $e_\phi$ the angular unit vector of the base,
and $k_n=k/(1-nk)$. Since
\[
 \Hess_{\R^2}F=-\frac{\nu^2-1}{u^2}F\, e_\phi^\flat\otimes e_\phi^\flat,
 \qquad |\nabla F|\le q\nu<1 ,
\]
the ambient base Ricci block is
$\lambda\, e_\phi^\flat\otimes e_\phi^\flat$ for
$\lambda=3(\nu^2-1)/u^2$. There are no base-to-sphere mixed
terms. In this collar $u\ge 1/2$ and $\lambda=O(s^2/u^2)$. Also
\[
 \frac{F_t}{q}=\sin(s+s^2\phi)-s^2\sin\phi\cos(s+\nu\phi)
                        \ge s/2,\qquad F_y/q\ge 1/2 .
\]
For the second inequality use $F_y/q=\cos(s+s^2\phi)+
s^2\cos\phi\cos(s+\nu\phi)$. Since $p'\le0$ and
$|p'|\le5s$, it follows that $F_{\rm out}:=\partial_{-N}F\ge c q s$.
The eigenvalues of $L$ are $-k_n$ and $-F_{\rm out}/F$
three times, so $L\le0$ and $-\tr L\ge c s/u$, using $F\le qu$. Along the parallel
with arclength $\sigma$,
\[
 F_{\sigma\sigma}=\Hess F(T,T)-k_n F_{\rm out}\le0.
\]
Its induced metric is $d\sigma^2+F^2g_{S^3}$. Thus
$\Ric(h_n)\ge0$, with meridional entry at least
$\lambda\langle T,e_\phi\rangle^2$, by the warped-product
formulas. In particular
\begin{equation}\label{mixed}
 |\Ric_g(N,T)|^2
   \le \lambda\,\Ric(h_n)(T,T)
   \le C s\,(-\tr L)\,\Ric(h_n)(T,T).
\end{equation}
In the last inequality we used $\lambda/(-\tr L)\le C s/u\le C's$.
On the radial part the mixed entries vanish exactly.

\subsection{A smooth double with the same exact inner cones}

Use signed $n$ on the double. Choose smooth even $w$ equal to
$|n|$ for $|n|\ge\eta$, with $0\le w'\le1$ for $n\ge0$ and
$w''\ge(1-w'^2)/\eta$. For example on $|n|<\eta$ put
$w'=\tanh((n/\eta)/(1-(n/\eta)^2))$ and $w(\eta)=\eta$.
Use
\[
                         dn^2+h_{w(n)} .
\]
This is smooth and invariant. We include the matrix check since
the original cone has a radial Ricci kernel. For $n\ge0$
put $d=w'$. With all quantities on the right evaluated at $w(n)$,
the normal, mixed and tangential entries of the new Ricci tensor
are respectively
\begin{align*}
 d^2\Ric_{NN}-w''\tr L,\qquad
 d\,\Ric_{N\cdot},\qquad
 d^2\Ric_{\tan}+(1-d^2)\Ric(h_w)-w'' L .
\end{align*}
These are \eqref{shape} with shape operator $d\,h_w^{-1}L$.
The tangential tensor in the display has both indices lowered.
Subtract $d^2$ times the original positive semidefinite tensor.
On the graph the only remaining mixed entry is in the
$(N,T)$-plane. Writing $H=\Ric(h_w)(T,T)$ and
$B=\Ric_g(N,T)$, the residual block is
\[
 \begin{pmatrix}
    -w''\tr L & d(1-d)B\\
    d(1-d)B   & (1-d^2)H-w''L(T,T)
 \end{pmatrix}.
\]
Both diagonal entries are nonnegative. Since $d(1-d)\le1-d^2$,
\eqref{mixed} gives the determinant bound
\[
       (1-d^2)^2(-\tr L)H\big(\eta^{-1}-Cs\big)\ge0 .
\]
This argument includes $H=0$.
The other tangential directions have no coupling to this
two-plane. On the radial part both remaining diagonal blocks
are positive semidefinite and there is no mixed term.
Reflection covers $n\le0$. This argument has a width independent
of $s$, including on the thin cap. In particular no loss of
curvature or angular rescaling has been introduced on the two
inner cones.

\subsection{Exterior coordinates on the double}\label{sec:atlas}
We give the coordinate choices used to take $s\downarrow0$.
The base of each neck is a sector of angle $\ell$. To represent
it in a half-plane set
\begin{equation}\label{angle}
   \phi=\theta-(\pi-\ell)\beta(\theta),\qquad 0\le\theta\le\pi ,
\end{equation}
where $\beta$ is smooth, nondecreasing, zero for
$\theta\le2\pi/3$ and one for $\theta\ge3\pi/4$. This map is
increasing for small $s$. It leaves the physical polar coordinates
unchanged along the entire cut and agrees with ordinary angular
distance from the other end near $\theta=\pi$.
Let $\varsigma=-1$ on the left and $+1$ on the right. In the
separate half-planes put
\[
          x_0=\varsigma(1-u\cos\theta),\qquad y_0=u\sin\theta .
\]
The centers are at $(-1,0)$ and $(1,0)$ in these coordinates.

In the region $y_0>1/4$ straighten the seam as follows.
Let $Y$ be the height of the foot on the graph and $n\ge0$
the inward distance on each side. Near the seam,
\begin{equation}\label{chart}
   x_0=\varsigma\left(1-p(Y)+\frac{n}{\sqrt{1+p'(Y)^2}}\right),
   \qquad y_0=Y+\frac{np'(Y)}{\sqrt{1+p'(Y)^2}} .
\end{equation}
Use $(x,y)=(\varsigma n,Y)$ on $n\le 2\eta$, and interpolate
to $(x_0,y_0)$ by a fixed smooth cutoff in $n$ equal to one
on the original coordinates for $n\ge1/10$. For $Y\ge1/8$
the map in \eqref{chart} differs from $(\varsigma n,Y)$ by
$O_R(s)$ in every fixed derivative through the interpolation strip.
It is given by the identity in these coordinates above $8R$.
The normal chart here extends to $n=1/10$ by the same normal
map formula since $p'=O_R(s)$ and $p''=O_R(s)$ there.
The interpolation is a coordinate change. In the variables
$(\varsigma n,Y)$ its derivative differs from $I$ by less
than $1/2$ on a convex strip for small $s$, and it agrees with
the original chart at the far edge. To check coverage, fix a target height $y\ge1/3$. For each
$n\in[0,1/10]$ there is a unique $Y$ at this height, since
$\partial_Y y=1+O_R(s)$ and $|y-Y|=O_R(s)$ on $Y\ge1/8$.
Along this level the derivative of $\varsigma x$ with respect
to $n$ is $1+O_R(s)>0$. Thus each half covers the interval
from $x=0$ to its unchanged edge at $n=1/10$ exactly once.
The original chart continues from that edge. The two sides
join smoothly across $x=0$. At lower heights
we only need exterior coordinates on the far wings $|x_0|>2$,
where we take $(x,y)=(x_0,y_0)$. These prescriptions agree
on the overlap. The caps themselves retain their original
cone charts.

On the straight part $p(Y)=1+a-mY$ where $a=O(s^2)$.
In normal coordinates the base metric is
$dn^2+(1+m^2)dY^2$. It is unchanged by the smoothing of the
parallel metrics, since the coefficient of $dY^2$ is independent
of $n$. With $n$ now signed, the sphere radius for $|n|<\eta$ is
\[
 F\left(1+a-mY-\frac{w(n)}{\sqrt{1+m^2}},
           Y-\frac{mw(n)}{\sqrt{1+m^2}}\right).
\]
For fixed $R$ this function is $qY+O_R(s)$ in $C^2$ on
$1/3\le Y\le 6R$. Indeed, at $s=0$ the formula for $F$
is $F(t,y)=qy$, independent of $t$, and the derivatives
of $w$ are bounded independently of $s$. The same conclusion
holds in the chart interpolation strip by \eqref{chart} and on
the rest of the neck away from $y=0$ by \eqref{angle}.
In particular, on $y\ge R/50$ out to radius $5R$ for $R$
large, the smoothed double $g_{\rm in}$ satisfies
\begin{equation}\label{model}
        g_{\rm in}=g_*+O_R(s)\text{ in } C^2,\qquad
        g_*=dx^2+dy^2+q^2y^2g_{S^3}.
\end{equation}
Here and below tensor estimates on $S^3$ use a fixed finite
system of charts with relatively compact subcharts. For fixed
$R$, small $s$ keeps this whole region away from the two
angular smoothing bands, which have width at most $s^2$.
The restriction to a positive height in \eqref{model} is important.

\subsection{Matching an exterior cone}\label{sec:outer}
Let $\chi$ be smooth, odd and equal to one on $[1/4,\infty)$.
In the exterior coordinates take
\[
             X=x-\chi(x/R),\qquad U=(X^2+y^2)^{1/2}.
\]
The horizontal map is increasing for large $R$. On each outer
cap use its cone radius for $U$ when $U\ge R$. This agrees
with the neck formula near its attachment, since there
$X=x\mp1$. Thus $U$ is defined on the whole exterior, with
no need to define it on the central cap.

The image of the neck charts contains the half-strip $y\ge1/3$
and also both regions $0\le y<1/3$, $|x|>2$. If $U\ge R$ and
$y<1/3$, then $|x|>2$ for large $R$. Since $x\mapsto X$ is
an odd diffeomorphism, this gives the entire exterior half-annulus
in the $(X,y)$-plane with its $S^3$ sections. Adding the two
outer caps completes every level of $U$ to a copy of $AC$.
In the neck charts the triangle inequality gives
$|u-U|\le1+\|\chi\|_\infty+O_R(s)$, by the formula for the
centers and the straightening estimate. On the two outer caps
$u=U$. The omitted low central region has bounded $u$, as does
the facing cap, which was cut at $u=1$. Thus truncating at a
large level of $U$ and removing small neighborhoods of the two
omitted tips leaves a compact region. Once the incoming ends
are filled, this product end is the unique end. Truncating it
does not change the fundamental group.

Let $g_{\rm out}$
be the exact cone of link $h_{AC}$ in these coordinates.
In \eqref{angle} for this cone use angle measured from the
positive $X$-axis, and replace $\beta$ by a smooth increasing
cutoff that is zero up to $\pi/4$, one from $3\pi/4$, and
satisfies $\beta(\pi-\theta)=1-\beta(\theta)$. The right end
gets cap $C$ and the left end cap $A$.

On $R\le U\le 2R$ where $y\le R/10$ the two metrics agree
identically. Indeed, $|x|>R/4$ and $X=x\mp1$. The two radii
therefore coincide and the angular distance from the respective
outer ray is the ordinary polar angle from that ray in both
constructions. This angle is at most $\arcsin(1/10)$.
The cap collars and their smoothings are identical. This proves
agreement on the entire low part, including both caps.

On $R\le U\le2R$ interpolate the two tensors by a smooth
cutoff in $U/R$ constant near the ends. Denote the metric
so obtained by $g$, keeping $g_{\rm in}$ inside and $g_{\rm out}$
outside. To quantify the only curvature error, write
\[
 \xi=x/R,\quad z=y/R,\quad
 \bar g=R^{-2}g,\quad
 \bar g_*=d\xi^2+dz^2+q^2z^2g_{S^3}
\]
in the scaled coordinates. For $z\ge1/50$ and $U/R\le5$,
\begin{equation}\label{scaled}
       \|\bar g-\bar g_*\|_{C^2}\le C/R+C_Rs .
\end{equation}
Indeed we need \eqref{model} for $g_{\rm in}$ only where
$U\le 2R$, in which case $(x^2+y^2)^{1/2}\le2R+\|\chi\|_\infty$.
It gives the second error term there. On $2R\le U\le5R$
only $g_{\rm out}$ occurs.
The exterior angular change is $O(s)$ in every fixed derivative
away from $z=0$ on this compact scaled region. The horizontal
change is $\xi\mapsto\xi-\chi(\xi)/R$, at distance $O(1/R)$
from the identity in $C^3$. The cutoff has uniformly bounded
derivatives here since it varies only for $1\le U/R\le2$.

The model $\bar g_*$ has nonnegative Ricci curvature, being
a product of a line with a round cone of link radius $q<1$.
Consequently
\begin{equation}\label{ricerror}
    \Ric_{\bar g}\ge -(C/R+C_Rs)\bar g
       \quad\text{on }\{1\le U/R\le2,\ z\ge1/10\},
\end{equation}
and $\Ric_{\bar g}\ge0$ elsewhere. In particular the first
constant in \eqref{ricerror} is independent of $R$. The term
$C_Rs$ will be made small only after fixing $R$.

\subsection{A conformal correction with exact ends}
For dimension five set
$\mathcal L_h f=3\Hess_h f+(\Delta_hf)h$. We use
\begin{equation}\label{conformal}
 \Ric(e^{-2f}h)=\Ric(h)+\mathcal L_h f+
                 3(df\otimes df-|df|_h^2 h).
\end{equation}
In the scaled model the Hessian of $z$ has two zero eigenvalues
and three eigenvalues $1/z$. By \eqref{scaled}, for large $R$
and then small $s$, we have
\begin{equation}\label{heightgain}
          \mathcal L_{\bar g}z\ge c\bar g,\qquad
          |dz|_{\bar g}\le2
\end{equation}
on $z\ge1/50$ up to $U=5R$, for a fixed $c>0$.
Choose a smooth convex function $\psi$, zero below $1/40$,
with $0\le\psi'\le1$ and $\psi'=1$ from $1/10$ on. Use
\[
                         f_1=\frac K R\psi(z)
\]
out to $U=5R$, extending by zero below the coordinate region
and across the caps. The gain in \eqref{conformal} relative to
$\bar g$ is at least
\[
                    \frac{cK}R\psi'-\frac{12K^2}{R^2}(\psi')^2 .
\]
Here the term containing $\psi''$ is positive semidefinite.
Choose $K$ so that $cK/2>C+1$ in \eqref{ricerror}. Take
$R$ large enough that $12K/R<c/2$, and finally choose $s$
so small that $C_Rs<1/R$ and the preceding chart and curvature
estimates hold. The gain is nonnegative and dominates the
entire loss on the set in \eqref{ricerror}. Scaling back by
$R^2$ proves $\Ric(e^{-2f_1}g)\ge0$ out to $U=5R$.
The two incoming ends are unchanged.

To recover an exact outgoing cone, on $2R\le U\le5R$ put
\[
               b=20K/R,\qquad f_2=b\log(U/(3R)).
\]
We included $b<\min(\epsilon,1/2)$ in the choice of $R$.
Here $g$ is the exact cone over $h_{AC}$. With
$\tilde U=Ue^{-f_2}/(1-b)$ one has
\[
               e^{-2f_2}g=d\tilde U^2+
                           \tilde U^2(1-b)^2h_{AC}.
\]
This metric has nonnegative Ricci curvature. On the overlap
use a smooth convex maximum of $f_1,f_2$, equal to the usual
maximum if $|f_1-f_2|\ge K/R$. For example convolve the absolute
value in $(f_1+f_2+|f_1-f_2|)/2$ with an even nonnegative
kernel of mass one supported in $[-K/R,K/R]$. The resulting
function has gradient a convex combination of the two gradients
and Hessian the same combination of the Hessians plus a positive
semidefinite term. The quadratic term in \eqref{conformal} is
concave on each vector. This proves nonnegative Ricci curvature
on the overlap. At $U=2R$ we have $f_1-f_2>K/R$.
At $U=5R$ we have $f_2-f_1>K/R$ since $f_1\le5K/R$ and
$20\log(5/3)>10$. We may use $f_2$ alone beyond the overlap.

All changes preserve the simultaneous torus action. For three
round caps they preserve $O(4)$ and the interchange of the
two sides. In particular this interchange acts by $x\mapsto-x$
in the straightened chart, and the odd shift and symmetric
outer angular parametrization give the required reflection
of the outer link. This proves Proposition~\ref{merge} and
completes the construction.
\end{proof}

\clearpage
\phantomsection

\end{document}